\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.55cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{
  pdftitle={Sine-Regularized Products and the Taylor--Vieta Dual Route: Unified Representations of Integer Zeta Values, Cross-Order Relations for Odd Values, and Endpoint Normalization},
  pdfauthor={Zhongwei Liu},
  pdfsubject={Riemann zeta values, Taylor--Vieta identities, and endpoint normalization},
  pdfkeywords={Riemann zeta function, regularized sine product, Taylor--Vieta inversion, odd zeta values, endpoint normalization}
}
\usepackage[nameinlink,noabbrev]{cleveref}
\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\zetaR}{\zeta}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\lc}{\operatorname{lc}}
\title{\bfseries Sine-Regularized Products and the Taylor--Vieta Dual Route: Unified Representations of Integer Zeta Values, Cross-Order Relations for Odd Values, and Endpoint Normalization}
\author{Zhongwei Liu}
\date{Preprint version 2.4.5 --- 1 January 2027}
\begin{document}
\maketitle

\begin{abstract}
We develop an elementary construction from Euler's infinite sine product. The logarithmic even--odd decomposition of a one-sided regularized product recovers Euler's classical formula for even zeta values, without using the Gamma function or the Euler--Mascheroni constant, and yields an antisymmetric generating function and a unified logarithmic-sine integral extraction formula for odd values. A reciprocal scale $r=e/\pi$ and a Vieta power-sum recurrence give exact order-by-order identities between the Taylor-coefficient route and a finite-radical route. We further recover the common scale from the first even Taylor coefficient and construct labelled quadratic recovery formulas for adjacent odd zeta values from two consecutive odd-part coefficients.

The paper establishes a multiplicative structure for normalized antisymmetric Taylor coefficients. For $q_k=\beta_k/\zeta(2k+1)$, we prove a first-order recurrence, a second-order multiplicative identity with the scale eliminated, a joint recurrence involving the even-part coefficients, and a cross-order recurrence for even-zeta-normalized coefficients. Anchoring a Bernoulli-polynomial normalization kernel at Ap\'ery's constant $A=\zeta(3)$, we prove endpoint cancellation, a unique sign change, and rational-moment sign properties. These yield positive-term series, strict finite enclosures, and explicit target-order-uniform errors. A linear combination of the single-anchor formulas at arbitrary two target orders eliminates their common lower anchor and gives explicit Bernoulli-series relations between higher odd zeta values, including a concrete relation between $\zeta(5)$ and $\zeta(7)$.

We then extend the single-anchor construction to any fixed number of lower odd-zeta anchors, proving rationality and uniqueness of the normalization coefficients, the remainder sign law, and endpoint-cancellation optimality in the prescribed affine space. Four further sections treat arbitrary nonconsecutive anchors, strict comparison of normalized primitives, signed extrapolation of every fixed order from an actual Hausdorff moment representation, and a strict two-sided two-point enclosure. The strict two-sided construction provides an explicit finite enclosure; both endpoint errors satisfy the uniform order $O_p(4^{-N}(N+1)^{-2p-4})$. Its contribution is the certified two-sided interval, rather than a new error order beyond the earlier one-center estimate.
\end{abstract}



\section{Introduction and scope}
For $\Re(s)>1$, the Riemann zeta function is defined by
\begin{equation}\label{eq:E-zeta-def}
\zetaR(s)=\sum_{m=1}^{\infty}m^{-s}.
\end{equation}
Euler's classical formula states that
\begin{equation}\label{eq:E-euler-even}
\zetaR(2n)=(-1)^{n+1}\frac{B_{2n}(2\pi)^{2n}}{2(2n)!},\qquad n\ge1,
\end{equation}
where $B_j$ denotes the Bernoulli numbers, with the convention $B_2=1/6$.
Standard background on the trigonometric, Bernoulli, and zeta identities
used below is collected in the NIST Digital Library of Mathematical
Functions; see \cite{DLMF}.

The paper begins with Euler's infinite product for the sine function. Through the even--odd decomposition of a regularized logarithm, and without using the Gamma function or the Euler--Mascheroni constant, we recover Euler's classical closed formula for even zeta values and construct an antisymmetric generating function together with a unified logarithmic-sine integral extraction formula for odd values. Introducing the reciprocal scale $r=e/\pi$ and its Vieta power-sum recurrence links the Taylor-coefficient route rigorously to a finite-radical route and gives exact dual-path identities order by order. The odd-order identity is an exact \emph{elementary closed-form inversion expression}: its denominator is made explicit as a finite radical through the Vieta power-sum recurrence, while its numerator is the corresponding Taylor coefficient of the antisymmetric generating function. That coefficient still contains information about the target zeta value, so the expression is an inversion identity rather than a finite evaluation formula in which the target value has been eliminated.

Beyond the single-order inversion, we use the first even-part Taylor coefficient to recover a common scale and two consecutive odd-part Taylor coefficients to construct labelled quadratic recovery formulas for adjacent odd zeta values. A fixed scaled-orthogonal frame provides sum, difference, product, and discriminant coordinates; strict positivity of the discriminant determines the positive square-root branch and yields explicit radical expressions for the adjacent pair.

We also establish a cross-order multiplicative structure for the antisymmetric Taylor coefficients. After normalization by the corresponding odd zeta values, the ratios satisfy a first-order recurrence and a second-order multiplicative identity that contains neither $e$ nor $\pi$ explicitly. The even-part Taylor coefficients yield a joint recurrence. In a separate analytic direction, Ap\'ery's constant $A=\zeta(3)$ anchors a Bernoulli-polynomial normalization kernel. Endpoint cancellation, a unique sign change, and rational-moment sign properties give positive-term odd-zeta series, strict finite enclosures, and explicit target-order-uniform error estimates. Linear combinations at arbitrary pairs of target orders eliminate the common lower anchor and yield explicit Bernoulli-series relations between higher odd zeta values.

The single-anchor method is then extended to any fixed finite number of lower odd-zeta values. We prove rationality and uniqueness of the normalization coefficients, the remainder sign law, and endpoint-cancellation optimality in the prescribed affine space. The final four technical sections further extend normalization to arbitrary nonconsecutive anchors, establish strict comparison of normalized primitives and optimal anchor selection, derive an actual Hausdorff moment representation with signed extrapolation of every fixed order, and construct a strict two-sided two-point enclosure from an auxiliary moment sequence. The strict two-sided construction provides an explicit finite enclosure; both endpoint errors satisfy the uniform order $O_p(4^{-N}(N+1)^{-2p-4})$. This strengthens the earlier one-center estimate by certifying both sides, not by claiming a new error order.

Together these results form a continuous construction chain from sine regularization, parity-based coefficient extraction, Taylor--Vieta inversion and adjacent-value recovery to multiplicative coefficient recurrences, Ap\'ery-anchor elimination, multi-anchor endpoint normalization, and positive-moment discrete extrapolation. Related rapidly convergent odd-zeta series and integral representations
have been studied in several forms; see, for example,
Cvijovi\'c--Klinowski, Luo--Wang, and Srivastava
\cite{CvijovicKlinowski1997,CvijovicKlinowski2002,LuoWang2015,Srivastava2000}.

\subsection*{Constant field, terminology, and organization}
Throughout, the rising factorial (Pochhammer symbol) is defined by
\[
(x)_0:=1,\qquad (x)_m:=\prod_{j=0}^{m-1}(x+j)\quad(m\ge1),
\]
and the positive-part function is $x_+:=\max\{x,0\}$. All later uses follow these conventions.

Set
\begin{equation}\label{eq:E-K-def}
A:=\zetaR(3),\qquad K_0=\mathbb Q(\pi,e,A),\qquad \mathscr P=\mathbb Q[\pi^2,A].
\end{equation}
When radical expressions are discussed, $\operatorname{Rad}(K_0)$ denotes the set of elements obtained from $K_0$ by finitely many algebraic radical adjunctions. We prove arbitrary-precision finite enclosures for higher odd zeta values whose endpoints lie in $\mathscr P$; we do not prove that $\zeta(2n+1)\in\operatorname{Rad}(K_0)$ for $n\ge2$. The limit of a convergent sequence in $\mathscr P$ lies in its closure in $\mathbb R$, but this does not imply membership in any finite radical extension.

To avoid terminological ambiguity, we call the identity in \cref{eq:E-odd-vieta} an \emph{elementary closed-form inversion identity}. The phrase emphasizes the finite-radical Vieta expression for the scale factor and its exact, order-by-order identity with the Taylor-coefficient route. The Taylor coefficient in the numerator still contains information about the corresponding target zeta value. Thus the terminology does not mean that the target has been evaluated by a finite radical formula involving only preassigned basic constants.

The paper is organized as follows. Section 2 establishes the regularized sine product, logarithmic parity splitting, and the single-order Taylor--Vieta dual route. Section 3 proves the adjacent odd-zeta Taylor--Vieta recovery theorem and the adjacent-cell overlap identity. Section 4 constructs the rational polynomial family satisfying a second-order differential recurrence and derives its common generating function. Section 5 proves the endpoint extraction formula for even values and the logarithmic-sine integral extraction formula for odd values. Section 6 develops the Ap\'ery single-anchor normalization and the sign properties of the residual kernel; Section 7 gives the rational-coefficient positive series for odd zeta values. Section 8 establishes multiplicative recurrences for antisymmetric Taylor coefficients and eliminates the common anchor at arbitrary pairs of target orders. Section 9 proves strict finite enclosures, nesting, and uniform errors. Section 10 extends the construction to any fixed number of lower odd-zeta anchors and proves uniqueness, endpoint-cancellation optimality, corrected-endpoint acceleration, and two-point discrete extrapolation based on positive Bernoulli--Beta moments. Sections 11--14 extend the method to arbitrary nonconsecutive anchors, prove strict primitive comparison and nearest-anchor optimality, derive arbitrary-order signed extrapolation from an actual Hausdorff moment representation, and establish a strict two-sided two-point correction. Sections 15 and 16 provide examples and conclusions.

\section{Sine regularization and the Taylor--Vieta dual route}
\subsection{The logarithmic parity split}
For $|u|<1$,
\begin{equation}\label{eq:E-log-odd}
\log\frac{1+u}{1-u}=2u+2\sum_{j=1}^{\infty}\frac{u^{2j+1}}{2j+1}.
\end{equation}
This follows by subtracting the power series for $\log(1-u)$ from that for $\log(1+u)$; the even powers cancel.

Euler's sine product gives
\begin{equation}\label{eq:E-sine-product}
\frac{\sin(\pi x)}{\pi x}=\prod_{m=1}^{\infty}\left(1-\frac{x^2}{m^2}\right)
=\prod_{m=1}^{\infty}\left(1+\frac xm\right)\left(1-\frac xm\right).
\end{equation}
For $|x|<1$, taking logarithms and using absolute convergence on every compact subinterval yields
\begin{equation}\label{eq:E-even-series}
\log\frac{\sin(\pi x)}{\pi x}
=-\sum_{n=1}^{\infty}\frac{\zetaR(2n)}n x^{2n}.
\end{equation}
Indeed, for $0<\rho<1$,
\[
\sum_{m\ge1}\sum_{n\ge1}\frac{\rho^{2n}}{nm^{2n}}
\le \zetaR(2)\sum_{n\ge1}\frac{\rho^{2n}}n<\infty,
\]
so the two sums may be interchanged.

Define
\begin{equation}\label{eq:E-G-def}
h_m(x)=\log\frac{1+x/m}{1-x/m}-\frac{2x}{m},\qquad
G(x)=\sum_{m=1}^{\infty}h_m(x),\quad |x|<1.
\end{equation}
By \cref{eq:E-log-odd},
\begin{equation}\label{eq:E-h-series}
h_m(x)=2\sum_{n=1}^{\infty}\frac{x^{2n+1}}{(2n+1)m^{2n+1}}.
\end{equation}
For each $0<\rho<1$ and $|x|\le\rho$,
\[
|h_m(x)|\le \frac{2\rho^3}{3(1-\rho^2)}m^{-3}.
\]
Hence $G$ converges absolutely and uniformly on compact subintervals of $(-1,1)$. Moreover,
\[
\sum_{m,n\ge1}\frac{2\rho^{2n+1}}{(2n+1)m^{2n+1}}
\le \frac{2\zetaR(3)}3\frac{\rho^3}{1-\rho^2}<\infty.
\]
Tonelli--Fubini therefore gives the odd generating formula
\begin{equation}\label{eq:E-G-series}
G(x)=2\sum_{n=1}^{\infty}\frac{\zetaR(2n+1)}{2n+1}x^{2n+1},\qquad |x|<1,
\end{equation}
so
\begin{equation}\label{eq:E-G-coeff}
\zetaR(2n+1)=\frac{2n+1}{2}[x^{2n+1}]G(x)
=\frac{G^{(2n+1)}(0)}{2(2n)!}.
\end{equation}
These coefficient identities are exact; by themselves they do not assert that the derivatives are independently computable by finitely many arithmetic operations and radicals.

\subsection{The one-sided regularized product}
Define the product as a product of the bracketed factors:
\begin{equation}\label{eq:E-Pi-def}
\Pi(x)=\prod_{m=1}^{\infty}\left[\left(1+\frac xm\right)e^{-x/m}\right],\qquad |x|<1.
\end{equation}
No separate unregularized products are introduced. On $|x|\le\rho<1$,
\[
\left|\log\left(1+\frac xm\right)-\frac xm\right|
\le \frac{\rho^2}{2(1-\rho)}m^{-2},
\]
so the logarithmic series converges locally uniformly and
\begin{equation}\label{eq:E-Pi-log}
\log\Pi(x)=\sum_{k=2}^{\infty}\frac{(-1)^{k+1}\zetaR(k)}k x^k.
\end{equation}
Consequently,
\begin{equation}\label{eq:E-Pi-parity}
\begin{aligned}
\log\Pi(x)+\log\Pi(-x)&=\log\frac{\sin(\pi x)}{\pi x},\\
\log\Pi(x)-\log\Pi(-x)&=G(x).
\end{aligned}
\end{equation}
Thus the even and odd generating functions arise as the even and odd logarithmic parts of a single regularized product.

\subsection{Taylor scaling and finite Vieta radicals}
Let
\begin{equation}\label{eq:E-rs}
r=\frac e\pi,\qquad s=r+r^{-1}=\frac e\pi+\frac\pi e.
\end{equation}
Since $0<e/\pi<1$, substitution $x\mapsto rx$ in \cref{eq:E-even-series} gives
\begin{equation}\label{eq:E-even-scaled}
\log\frac{\sin(ex)}{ex}
=-\sum_{n=1}^{\infty}\frac{\zetaR(2n)}n r^{2n}x^{2n}.
\end{equation}
For every integer $n\ge1$, define the unscaled and scaled
Taylor coefficients by
\[
\alpha_n:=[z^{2n}]\log\frac{\sin z}{z},
\qquad
a_n:=[x^{2n}]\log\frac{\sin(ex)}{ex}.
\]
Then $a_n=e^{2n}\alpha_n$.  Expanding the logarithm as a finite
coefficient extraction gives
\begin{equation}\label{eq:E-alpha-finite}
\alpha_n=(-1)^n\sum_{\ell=1}^{n}\frac{(-1)^{\ell+1}}\ell
\sum_{\substack{j_1+\cdots+j_\ell=n\\j_i\ge1}}
\frac1{\prod_{i=1}^{\ell}(2j_i+1)!}\in\mathbb Q.
\end{equation}
Comparing the coefficient of $x^{2n}$ in
\cref{eq:E-even-scaled} gives
\begin{equation}\label{eq:E-even-r}
r^{2n}=-\frac{na_n}{\zetaR(2n)},
\qquad
\zetaR(2n)=-n\pi^{2n}\alpha_n.
\end{equation}
In particular, the unscaled even-order coefficient $\alpha_n$ is a finite
rational combination, while $a_n=e^{2n}\alpha_n$ records the scale.

For the odd part,
\begin{equation}\label{eq:E-odd-scaled}
G(rx)=2\sum_{n=1}^{\infty}\frac{\zetaR(2n+1)}{2n+1}r^{2n+1}x^{2n+1},
\end{equation}
so, for odd $k\ge3$,
\begin{equation}\label{eq:E-odd-r}
r^k=\frac{k}{2\zetaR(k)}[x^k]G(rx).
\end{equation}

Define the Vieta power sums by
\begin{equation}\label{eq:E-Pk-recurrence}
\mathcal P_0(s)=2,\qquad \mathcal P_1(s)=s,\qquad
\mathcal P_{k+1}(s)=s\mathcal P_k(s)-\mathcal P_{k-1}(s)
\quad(k\ge1).
\end{equation}
Because $r$ and $r^{-1}$ are the roots of $X^2-sX+1=0$,
\[
\mathcal P_k(s)=r^k+r^{-k},\qquad k\ge0.
\]
For every integer $k\ge1$, the explicit polynomial formula is
\begin{equation}\label{eq:E-Pk}
\mathcal P_k(s)=r^k+r^{-k}
=\sum_{j=0}^{\lfloor k/2\rfloor}(-1)^j\frac{k}{k-j}\binom{k-j}{j}s^{k-2j}.
\end{equation}
The value $\mathcal P_0(s)=2$ is specified separately.
Since $0<r<1$,
\begin{equation}\label{eq:E-vieta-r}
\sqrt{\mathcal P_k(s)^2-4}=r^{-k}-r^k,
\qquad
r^k=\frac{\mathcal P_k(s)-\sqrt{\mathcal P_k(s)^2-4}}2.
\end{equation}
Equating \cref{eq:E-odd-r,eq:E-vieta-r} yields
\begin{equation}\label{eq:E-odd-vieta}
\zetaR(2n+1)=
\frac{(2n+1)[x^{2n+1}]G(rx)}
{\mathcal P_{2n+1}(s)-\sqrt{\mathcal P_{2n+1}(s)^2-4}}.
\end{equation}
This is the elementary closed-form inversion identity in the coefficient-encoded sense defined above. The radical denominator is explicit, but the numerator retains the target zeta value.

For a direct finite-cutoff check, define
\[
G_M(x)=\sum_{m=1}^{M}\left[\log\frac{1+x/m}{1-x/m}-\frac{2x}{m}\right].
\]
For odd $k\ge3$,
\begin{equation}\label{eq:E-finite-cutoff}
\frac{k[x^k]G_M(rx)}{\mathcal P_k(s)-\sqrt{\mathcal P_k(s)^2-4}}
=\sum_{m=1}^{M}\frac1{m^k}.
\end{equation}
The radical removes the scale factor, but the infinite sum becomes $\zeta(k)$ only after $M\to\infty$.

\section{Taylor--Vieta Recovery of Adjacent Odd Zeta Values}
\label{sec:adjacent-taylor-vieta}

Building on the sine regularization and the Taylor--Vieta dual route established in Section 2, this section treats the joint recovery of adjacent odd zeta values, $\zeta(2n+1)$ and $\zeta(2n+3)$. The first even-part Taylor coefficient determines a common scale, while two consecutive odd-part Taylor coefficients determine the adjacent-value coordinates. A fixed invertible two-dimensional linear transformation produces sum, difference, product, and discriminant coordinates. Strict positivity of the discriminant selects the positive square-root branch and yields labelled quadratic recovery formulas.

\subsection{Even and odd Taylor data and scale recovery}
\label{subsec:adjacent-coefficients}

Retain the notation of Section 2 and put
\[
 F_e(x)=\log\frac{\sin(ex)}{ex},\qquad G_r(x)=G(rx),\qquad r=\frac e\pi.
\]
Define
\[
 a_1=[x^2]F_e(x),\qquad
 \beta_k=[x^{2k+1}]G_r(x)\quad(k\ge1).
\]
By \cref{eq:E-even-scaled,eq:E-odd-scaled} and the local uniform absolute convergence and double-sum interchange already proved in Section 2, we have
\begin{equation}
 a_1=-\zetaR(2)r^2=-\frac{e^2}{6},\qquad
 \beta_k=\frac{2\zetaR(2k+1)}{2k+1}r^{2k+1}.
 \label{eq:adjacent-alpha-beta}
\end{equation}
Since $\zetaR(2)=\pi^2/6$, define the positive scale
\begin{equation}
 \rho:=r^{-1}=\sqrt{\frac{\zetaR(2)}{-a_1}}
 =\sqrt{-\frac{\pi^2}{6a_1}}=\frac\pi e>0.
 \label{eq:adjacent-rho}
\end{equation}
Here $a_1$ is the quadratic Taylor coefficient of the scaled function $F_e$; it is distinct from the coefficient $\alpha_1=-1/6$ of the unscaled function $\log(\sin z/z)$ used in Section 2. This distinction prevents the incorrect identification of $a_1=-e^2/6$ with the unscaled coefficient $\alpha_1$.

\subsection{Taylor coordinates for an adjacent odd-zeta pair}
\label{subsec:adjacent-zeta-coordinates}

Fix $n\ge1$ and define
\begin{align}
 \widehat Z_n&:=\frac{2n+1}{2}\,\beta_n\rho^{2n+1},
 \label{eq:adjacent-Zhat-n}\\
 \widehat Z_{n+1}&:=\frac{2n+3}{2}\,\beta_{n+1}\rho^{2n+3}.
 \label{eq:adjacent-Zhat-nplus}
\end{align}
Substituting \eqref{eq:adjacent-alpha-beta} and $\rho=r^{-1}$ gives, term by term,
\begin{equation}
 \boxed{\widehat Z_n=\zetaR(2n+1),\qquad
 \widehat Z_{n+1}=\zetaR(2n+3).}
 \label{eq:adjacent-Zhat-identification}
\end{equation}
Thus the two Taylor sectors have distinct roles: $a_1$ determines the common scale $\rho$ through \eqref{eq:adjacent-rho}, while $\beta_n$ and $\beta_{n+1}$ encode the two adjacent odd-order values.

\subsection{A fixed scaled-orthogonal frame and Vieta coordinates}
\label{subsec:adjacent-vieta-frame}

Define the fixed linear transformation
\begin{equation}
 \begin{pmatrix}R_n\\ R_n^{\dagger}\end{pmatrix}
 :=M\begin{pmatrix}\widehat Z_n\\\widehat Z_{n+1}\end{pmatrix},
 \qquad
 M:=\begin{pmatrix}2&1\\-1&2\end{pmatrix}.
 \label{eq:adjacent-frame}
\end{equation}
A direct calculation gives
\begin{equation}
 M^{\mathsf T}M=5I_2,\qquad \det M=5,\qquad
 M^{-1}=\frac15\begin{pmatrix}2&-1\\1&2\end{pmatrix}.
 \label{eq:adjacent-frame-inverse}
\end{equation}
Thus the transformation is invertible, with
\begin{equation}
 \begin{pmatrix}\widehat Z_n\\\widehat Z_{n+1}\end{pmatrix}
 =\frac15\begin{pmatrix}2&-1\\1&2\end{pmatrix}
 \begin{pmatrix}R_n\\R_n^{\dagger}\end{pmatrix}.
 \label{eq:adjacent-frame-recovery}
\end{equation}
Define the sum, difference, product, and discriminant coordinates by
\begin{equation}
 \begin{aligned}
 S_n&:=R_n+R_n^{\dagger},&
 H_n&:=R_n-R_n^{\dagger},\\
 P_n&:=R_nR_n^{\dagger},&
 \Delta_n&:=S_n^2-4P_n.
 \end{aligned}
 \label{eq:adjacent-SPHD-def}
\end{equation}
Expanding \eqref{eq:adjacent-frame} yields
\begin{align}
 R_n&=2\widehat Z_n+\widehat Z_{n+1},
 \label{eq:adjacent-R-expand}\\
 R_n^{\dagger}&=-\widehat Z_n+2\widehat Z_{n+1},
 \label{eq:adjacent-Rdag-expand}\\
 S_n&=\widehat Z_n+3\widehat Z_{n+1},
 \label{eq:adjacent-S-expand}\\
 H_n&=3\widehat Z_n-\widehat Z_{n+1},
 \label{eq:adjacent-H-expand}\\
 P_n&=(2\widehat Z_n+\widehat Z_{n+1})
       (2\widehat Z_{n+1}-\widehat Z_n).
 \label{eq:adjacent-P-expand}
\end{align}
By the definition of the discriminant,
\begin{align}
 \Delta_n
 &=(R_n+R_n^{\dagger})^2-4R_nR_n^{\dagger}\notag\\
 &=(R_n-R_n^{\dagger})^2=H_n^2.
 \label{eq:adjacent-discriminant-square}
\end{align}

\subsection{Positivity of the discriminant and the square-root branch}
\label{subsec:adjacent-branch}

\begin{lemma}[Strict order of adjacent odd zeta values]
\label{lem:adjacent-zeta-order}
For every $n\ge1$,
\[
 \zetaR(2n+1)>\zetaR(2n+3)>1.
\]
\end{lemma}
\begin{proof}
By the defining series,
\[
 \zetaR(2n+1)-\zetaR(2n+3)
 =\sum_{m=1}^{\infty}
 \left(m^{-(2n+1)}-m^{-(2n+3)}\right).
\]
Every summand is nonnegative, and every summand with $m\ge2$ is strictly positive, so the difference is strictly positive. Also,
\[
 \zetaR(2n+3)=1+\sum_{m=2}^{\infty}m^{-(2n+3)}>1.
\]
\end{proof}

\begin{lemma}[The positive discriminant branch]
\label{lem:adjacent-positive-branch}
For every $n\ge1$,
\[
 H_n=3\zetaR(2n+1)-\zetaR(2n+3)>0,
 \qquad \Delta_n=H_n^2>0.
\]
The positive real square root is therefore uniquely determined by
\begin{equation}
 \boxed{\sqrt{\Delta_n}=H_n.}
 \label{eq:adjacent-positive-root}
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:adjacent-Zhat-identification}, \eqref{eq:adjacent-H-expand}, and Lemma \ref{lem:adjacent-zeta-order},
\[
 H_n=3\zetaR(2n+1)-\zetaR(2n+3)
 >2\zetaR(2n+1)>0.
\]
Equation \eqref{eq:adjacent-discriminant-square} now gives $\Delta_n=H_n^2>0$. Since $H_n$ is positive real, the positive real square root is exactly $H_n$.
\end{proof}

\subsection{The Vieta quadratic and adjacent-value recovery}
\label{subsec:adjacent-root-formula}

\begin{theorem}[Taylor--Vieta recovery of adjacent odd zeta values]
\label{thm:adjacent-taylor-vieta}
Let $a_1,\beta_k,\rho$ be as in \eqref{eq:adjacent-alpha-beta}--\eqref{eq:adjacent-rho}. For any $n\ge1$, construct $R_n,R_n^{\dagger},S_n,H_n,P_n,\Delta_n$ from \eqref{eq:adjacent-Zhat-n}--\eqref{eq:adjacent-Zhat-nplus}, \eqref{eq:adjacent-frame}, and \eqref{eq:adjacent-SPHD-def}. Then:
\begin{enumerate}[label=(\roman*)]
 \item $R_n,R_n^{\dagger}$ are the roots of
 \begin{equation}
  \boxed{X^2-S_nX+P_n=0};
  \label{eq:adjacent-vieta-quadratic}
 \end{equation}
 \item the discriminant satisfies $\Delta_n=H_n^2>0$, and its positive real square root is $H_n$;
 \item the roots are ordered by $R_n>R_n^{\dagger}$, and the adjacent odd zeta values are recovered by
 \begin{align}
  \boxed{\zetaR(2n+1)=\frac{S_n+3\sqrt{\Delta_n}}{10},}
  \label{eq:adjacent-zeta-first}\\
  \boxed{\zetaR(2n+3)=\frac{3S_n-\sqrt{\Delta_n}}{10}.}
  \label{eq:adjacent-zeta-second}
 \end{align}
\end{enumerate}
All of $S_n,H_n,P_n,\Delta_n$ are constructed from $a_1,\beta_n,\beta_{n+1}$ and the known constant $\zetaR(2)$ by finitely many field operations and one positive square-root operation; the square root $\sqrt{\Delta_n}$ in the recovery formulas is the uniquely determined positive real root. This statement treats the Taylor coefficients as input data; it does not assert that the odd coefficients have themselves been independently evaluated.
\end{theorem}

\begin{proof}
By \eqref{eq:adjacent-Zhat-identification},
\[
 \widehat Z_n=\zetaR(2n+1),\qquad
 \widehat Z_{n+1}=\zetaR(2n+3).
\]
By \eqref{eq:adjacent-SPHD-def},
\[
 S_n=R_n+R_n^{\dagger},\qquad P_n=R_nR_n^{\dagger}.
\]
Consequently,
\[
 (X-R_n)(X-R_n^{\dagger})
 =X^2-(R_n+R_n^{\dagger})X+R_nR_n^{\dagger}
 =X^2-S_nX+P_n,
\]
which proves the first assertion.

By \eqref{eq:adjacent-discriminant-square} and Lemma \ref{lem:adjacent-positive-branch},
\[
 \sqrt{S_n^2-4P_n}=\sqrt{H_n^2}=H_n>0.
\]
The quadratic formula therefore gives the ordered roots
\[
 R_n=\frac{S_n+\sqrt{\Delta_n}}2,
 \qquad
 R_n^{\dagger}=\frac{S_n-\sqrt{\Delta_n}}2.
\]
Substitution into the inverse frame \eqref{eq:adjacent-frame-recovery} yields
\[
 \widehat Z_n=\frac15(2R_n-R_n^{\dagger})
 =\frac{S_n+3\sqrt{\Delta_n}}{10},
\]
and
\[
 \widehat Z_{n+1}=\frac15(R_n+2R_n^{\dagger})
 =\frac{3S_n-\sqrt{\Delta_n}}{10}.
\]
Using \eqref{eq:adjacent-Zhat-identification} proves \eqref{eq:adjacent-zeta-first} and \eqref{eq:adjacent-zeta-second}.

Finally, $\rho$ is constructed from $a_1$ and $\zetaR(2)$ by \eqref{eq:adjacent-rho}; $\widehat Z_n,\widehat Z_{n+1}$ are constructed from $\beta_n,\beta_{n+1}$ and $\rho$; and $R_n,R_n^{\dagger},S_n,H_n,P_n,\Delta_n$ are obtained from those coordinates by finitely many additions, subtractions, and multiplications. This proves the finite algebraic construction assertion.
\end{proof}

For direct verification, expanding \eqref{eq:adjacent-frame} gives the Taylor-coordinate formulas
\begin{align}
 R_n&=(2n+1)\beta_n\rho^{2n+1}
       +\frac{2n+3}{2}\beta_{n+1}\rho^{2n+3},
 \label{eq:adjacent-R-beta}\\
 R_n^{\dagger}&=-\frac{2n+1}{2}\beta_n\rho^{2n+1}
       +(2n+3)\beta_{n+1}\rho^{2n+3},
 \label{eq:adjacent-Rdag-beta}\\
 S_n&=\frac{2n+1}{2}\beta_n\rho^{2n+1}
       +\frac{3(2n+3)}2\beta_{n+1}\rho^{2n+3},
 \label{eq:adjacent-S-beta}\\
 H_n&=\frac{3(2n+1)}2\beta_n\rho^{2n+1}
       -\frac{2n+3}{2}\beta_{n+1}\rho^{2n+3},
 \label{eq:adjacent-H-beta}\\
 P_n&=\left((2n+1)\beta_n\rho^{2n+1}
       +\frac{2n+3}{2}\beta_{n+1}\rho^{2n+3}\right)
 \notag\\
 &\quad\times\left(-\frac{2n+1}{2}\beta_n\rho^{2n+1}
       +(2n+3)\beta_{n+1}\rho^{2n+3}\right).
 \label{eq:adjacent-P-beta}
\end{align}

\subsection{Overlap consistency of adjacent cells}
\label{subsec:adjacent-cell-overlap}

By Theorem \ref{thm:adjacent-taylor-vieta}, the second value recovered from the $n$th cell is
\[
 \zetaR(2n+3)=\frac{3S_n-\sqrt{\Delta_n}}{10}.
\]
Applying the same theorem with index $n+1$, the first value recovered from the next cell is
\[
 \zetaR(2n+3)=\frac{S_{n+1}+3\sqrt{\Delta_{n+1}}}{10}.
\]
Hence the adjacent-cell overlap identity is
\begin{equation}
 \boxed{
 \frac{3S_n-\sqrt{\Delta_n}}{10}
 =\frac{S_{n+1}+3\sqrt{\Delta_{n+1}}}{10}.}
 \label{eq:adjacent-cell-overlap}
\end{equation}
Both sides equal the same intermediate value $\zetaR(2n+3)$. Thus this identity expresses consistency of the adjacent recovery coordinates rather than an additional independent relation assumption.

\subsection{A low-order example: \texorpdfstring{$\zeta(5)$ and $\zeta(7)$}{zeta(5) and zeta(7)}}
\label{subsec:adjacent-zeta5-zeta7}

Take $n=2$. Then
\[
 \widehat Z_2=\zetaR(5)=\frac52\beta_2\rho^5,
 \qquad
 \widehat Z_3=\zetaR(7)=\frac72\beta_3\rho^7.
\]
Consequently,
\begin{align}
 S_2&=\frac52\beta_2\rho^5+\frac{21}{2}\beta_3\rho^7,
 \label{eq:adjacent-S2}\\
 H_2&=\frac{15}{2}\beta_2\rho^5-\frac72\beta_3\rho^7,
 \label{eq:adjacent-H2}\\
 P_2&=\left(5\beta_2\rho^5+\frac72\beta_3\rho^7\right)
       \left(-\frac52\beta_2\rho^5+7\beta_3\rho^7\right),
 \label{eq:adjacent-P2}\\
 \Delta_2&=H_2^2.
 \label{eq:adjacent-Delta2}
\end{align}
It follows that
\begin{equation}
 \boxed{
 \begin{aligned}
 \zetaR(5)&=\frac{S_2+3\sqrt{\Delta_2}}{10},\\
 \zetaR(7)&=\frac{3S_2-\sqrt{\Delta_2}}{10}.
 \end{aligned}}
 \label{eq:adjacent-zeta5-zeta7}
\end{equation}
Here $\rho=\sqrt{\zetaR(2)/(-a_1)}$. Equations \eqref{eq:adjacent-S2}--\eqref{eq:adjacent-zeta5-zeta7} display the Taylor coordinates determined by $a_1,\beta_2,\beta_3$ and their labelled Vieta recovery of the adjacent pair; the coefficients $\beta_2$ and $\beta_3$ encode the fifth- and seventh-order target values, respectively.

\section{A second-order recurrence and a common polynomial family}
Let $U_0(t)=1$. For $n\ge1$, define the unique polynomial $U_n\in\Q[t]$ by
\begin{equation}\label{eq:E-U-rec}
U_n''(t)=-U_{n-1}(t),\qquad U_n'(1)=0,
\qquad \int_0^1U_n(t)\dd t=0.
\end{equation}
The two constants of integration are fixed by the last two conditions. In terms of Bernoulli polynomials,
\begin{equation}\label{eq:E-U-B}
U_n(t)=(-1)^n\frac{4^n}{(2n)!}B_{2n}\left(\frac t2\right).
\end{equation}
Writing $u_n=U_n(1)$, endpoint Taylor expansion gives
\begin{equation}\label{eq:E-U-expansion}
U_n(t)=\sum_{j=0}^{n}\frac{(-1)^ju_{n-j}}{(2j)!}(1-t)^{2j}.
\end{equation}

\begin{theorem}[Common mother function]\label{thm:E-mother}
For $|z|<\pi$, with convergence locally uniform in
$t\in[0,1]$ and $z$ on compact subdisks,
\begin{equation}\label{eq:E-Phi}
\Phi(t,z):=\sum_{n=0}^{\infty}U_n(t)z^{2n}
=\frac{z\cos((1-t)z)}{\sin z}.
\end{equation}
In particular,
\begin{equation}\label{eq:E-u-gen}
\sum_{n=0}^{\infty}u_nz^{2n}=\frac z{\sin z},\qquad
u_0=1,\qquad
u_n=\sum_{j=1}^{n}\frac{(-1)^{j+1}u_{n-j}}{(2j+1)!}.
\end{equation}
\end{theorem}
\begin{proof}
Set $F(t,z)=z\cos((1-t)z)/\sin z$, with its removable value at $z=0$. Direct differentiation shows
\[
\partial_t^2F+z^2F=0,\quad \partial_tF(1,z)=0,
\quad \int_0^1F(t,z)\dd t=1.
\]
Comparing coefficients in the Taylor series in $z$ shows that its coefficients satisfy exactly the recurrence and normalization in \cref{eq:E-U-rec}. Uniqueness gives the result. For each $R<\pi$, the function $F(t,z)$ is bounded on $[0,1]\times\{|z|=R\}$. Cauchy's coefficient estimate therefore gives $\sup_{0\le t\le1}|U_n(t)|\le M_RR^{-2n}$ for a constant $M_R$ independent of $n$; this proves local uniform convergence in $t$ and $z$. Setting $t=1$ and comparing coefficients with $\sin z/z$ gives the recurrence for $u_n$.
\end{proof}
The first values are
\[
u_0=1,\quad u_1=\frac16,\quad u_2=\frac7{360},\quad
u_3=\frac{31}{15120},\quad u_4=\frac{127}{604800}.
\]

\section{Unified extraction of even and odd zeta values}
Let
\begin{equation}\label{eq:E-L}
L(t)=\log\left(2\sin\frac{\pi t}{2}\right),\qquad 0<t\le1.
\end{equation}
As $t\downarrow0$,
\[
  L(t)=\log(\pi t)+O(t^2),
\]
so $L\in L^1(0,1)$.
\begin{theorem}[Unified extraction theorem]\label{thm:E-extract}
For each integer $n\ge1$,
\begin{equation}\label{eq:E-zeta-U}
\zetaR(2n)=-\frac{\pi^{2n}}2U_n(0),\qquad
\zetaR(2n+1)=\pi^{2n}\int_0^1U_n(t)L(t)\dd t.
\end{equation}
\end{theorem}
\begin{proof}
Let $J_{n,m}=\int_0^1U_n(t)\cos(\pi mt)\dd t$. Two integrations by parts give
\[
J_{n,m}=\frac{-U_n'(0)+J_{n-1,m}}{(\pi m)^2}.
\]
Since $U_n'(0)=\int_0^1U_{n-1}(t)\dd t$, we have $U_1'(0)=1$ and $U_n'(0)=0$ for $n\ge2$. As $J_{0,m}=0$, induction yields
\begin{equation}\label{eq:E-J}
J_{n,m}=-(\pi m)^{-2n}.
\end{equation}
The cosine series with these coefficients is absolutely and uniformly
convergent.  By uniqueness of the cosine Fourier expansion (equivalently,
completeness of $\{1,\cos(\pi mt):m\ge1\}$ in $L^2(0,1)$), it
represents $U_n$:
\[
U_n(t)=-2\sum_{m=1}^{\infty}\frac{\cos(\pi mt)}{(\pi m)^{2n}}.
\]
Define the Dirichlet eta function by
\[
  \eta(s)=\sum_{m=1}^{\infty}(-1)^{m-1}m^{-s},\qquad s>0.
\]
Evaluating the uniformly convergent cosine series at $t=1$ gives
\begin{equation}\label{eq:E-u-eta}
  \boxed{\pi^{2n}u_n=2\eta(2n).}
\end{equation}
At $t=0$ the same Fourier expansion gives the even formula.

For the odd formula, use the Abel-regularized Fourier series
\[
L_\lambda(t)=-\sum_{m=1}^{\infty}
  \frac{\lambda^m\cos(\pi mt)}m
=\frac12\log X_\lambda(t),
\qquad
X_\lambda(t):=(1-\lambda)^2+
4\lambda\sin^2\frac{\pi t}{2}.
\]
For $1/2\le\lambda<1$ and $0<t\le1$, the inequality
$\sin(\pi t/2)\ge t$ gives
\[
  2t^2\le X_\lambda(t)
  \le (1-\lambda)^2+4\lambda
  =(1+\lambda)^2\le4.
\]
Consequently, there is a constant $C$, independent of $\lambda$,
such that
\[
  |L_\lambda(t)|\le C+|\log t|.
\]
For every fixed $0<t\le1$,
\[
  L_\lambda(t)\longrightarrow
  \frac12\log\left(4\sin^2\frac{\pi t}{2}\right)
  =L(t)
  \qquad(\lambda\uparrow1).
\]
Since $U_n$ is bounded and $C+|\log t|\in L^1(0,1)$,
\[
  |U_n(t)L_\lambda(t)|
  \le \|U_n\|_\infty(C+|\log t|)
\]
is an integrable majorant independent of $\lambda$.  The dominated
convergence theorem therefore gives convergence of the integrals.
For each fixed $\lambda<1$, the Abel series is uniformly absolutely
convergent in $t$, so termwise integration gives
\[
\int_0^1U_n(t)L_\lambda(t)\dd t
=-\sum_{m=1}^{\infty}\frac{\lambda^mJ_{n,m}}m.
\]
As $-J_{n,m}/m=(\pi m)^{-2n}/m>0$, monotone convergence as
$\lambda\uparrow1$, together with \cref{eq:E-J}, yields
\[
\int_0^1U_n(t)L(t)\dd t
=-\sum_{m=1}^{\infty}\frac{J_{n,m}}m
=\pi^{-2n}\zetaR(2n+1).
\]
\end{proof}

\begin{proposition}[Equivalence with the Bernoulli--cotangent integral]\label{prop:E-cot}
Let $F_n(t)=\int_0^tU_n(v)\dd v$. Then
\[
F_n(t)=(-1)^n\frac{2^{2n+1}}{(2n+1)!}B_{2n+1}\left(\frac t2\right),
\]
and
\begin{equation}\label{eq:E-cot-equivalent}
\zetaR(2n+1)=(-1)^{n+1}\frac{(2\pi)^{2n+1}}{(2n+1)!}
\int_0^{1/2}B_{2n+1}(x)\cot(\pi x)\dd x.
\end{equation}
\end{proposition}
\begin{proof}
The Bernoulli derivative identity gives the formula for $F_n$. Since $F_n(0)=F_n(1)=0$ and $F_n(t)=O(t)$ as $t\downarrow0$, the boundary term $F_n(t)L(t)$ vanishes at both endpoints. Integration by parts in the odd formula of \cref{thm:E-extract}, followed by $t=2x$, proves \cref{eq:E-cot-equivalent}.
\end{proof}

\begin{remark}[Related Bernoulli--cotangent representations]
The Bernoulli-polynomial cotangent representation in \cref{eq:E-cot-equivalent} is also discussed by Scheufens (2013, equations (12)--(13)); related $\delta=1/2$ integral representations appear in Cvijovi\'c--Klinowski (2002)\cite{Scheufens2013,CvijovicKlinowski2002}.
\end{remark}

\begin{corollary}[Common generating functions]\label{cor:E-unified-gen}
For $|x|<1$,
\begin{equation}\label{eq:E-unified-gen}
\begin{aligned}
\sum_{n=1}^{\infty}\zetaR(2n)x^{2n}&=\frac{1-\pi x\cot(\pi x)}2,\\
\sum_{n=1}^{\infty}\zetaR(2n+1)x^{2n}
&=\int_0^1\frac{\pi x\cos((1-t)\pi x)}{\sin(\pi x)}L(t)\dd t.
\end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
The even identity follows by differentiating the logarithmic sine
product.  For the odd identity, first note that
\[
\begin{aligned}
  \int_0^1L(t)\,\dd t
  &=\frac2\pi\int_0^{\pi/2}\log(2\sin u)\,\dd u\\
  &=\frac2\pi\left(\frac\pi2\log2
       -\frac\pi2\log2\right)=0,
\end{aligned}
\]
where we used the classical integral
$\int_0^{\pi/2}\log(\sin u)\,\dd u=-(\pi/2)\log2$.
Also, $L(t)=\log(\pi t)+O(t^2)$ as $t\downarrow0$, so
$L\in L^1(0,1)$.  For fixed $|x|<1$, the series for
$\Phi(t,\pi x)$ converges
uniformly in $t\in[0,1]$, while $L\in L^1(0,1)$; hence it may be
integrated term by term.  By \cref{thm:E-extract},
\[
\begin{aligned}
  \int_0^1\Phi(t,\pi x)L(t)\,\dd t
  &=\sum_{n=0}^{\infty}(\pi x)^{2n}
       \int_0^1U_n(t)L(t)\,\dd t\\
  &=0+\sum_{n=1}^{\infty}\zetaR(2n+1)x^{2n}.
\end{aligned}
\]
The $n=0$ term vanishes precisely because $U_0=1$ and
$\int_0^1L=0$.  Substituting
$\Phi(t,\pi x)=\pi x\cos((1-t)\pi x)/\sin(\pi x)$ proves the
second identity.
\end{proof}

\section{Ap\'ery anchoring and the single-anchor residual kernel}
From \cref{thm:E-extract},
\begin{equation}\label{eq:E-A-U1}
\int_0^1U_1(t)L(t)\dd t=\frac A{\pi^2}.
\end{equation}
For $n\ge2$, define
\begin{equation}\label{eq:E-V-single}
\delta_n=u_{n-1}-6u_n,\qquad V_n(t)=U_n(t)-6u_nU_1(t).
\end{equation}
Then $V_n(1)=V_n'(1)=0$ and $\int_0^1V_n=0$, while
\begin{equation}\label{eq:E-A-normalized}
\zetaR(2n+1)=6u_n\pi^{2n-2}A+\pi^{2n}\int_0^1V_n(t)L(t)\dd t.
\end{equation}
Moreover,
\begin{equation}\label{eq:E-V-expansion}
V_n(t)=-\frac{\delta_n}{2}(1-t)^2
+\sum_{j=2}^{n}\frac{(-1)^ju_{n-j}}{(2j)!}(1-t)^{2j}.
\end{equation}

\begin{lemma}[Positivity of the single-anchor endpoint coefficient]
\label{lem:E-delta-positive}
For every $n\ge2$, $\delta_n=u_{n-1}-6u_n>0$.
\end{lemma}
\begin{proof}
By \cref{eq:E-u-eta} and the alternating-series bounds, for $s\ge2$,
\[
  1-2^{-s}<\eta(s)<1.
\]
Therefore, for $n\ge2$,
\[
  \frac{u_{n-1}}{u_n}
  =\pi^2\frac{\eta(2n-2)}{\eta(2n)}
  >\frac{3\pi^2}{4}>6,
\]
where the last inequality follows from $\pi^2>8$.  Thus
$u_{n-1}>6u_n$ and $\delta_n>0$.
\end{proof}

\begin{lemma}\label{lem:E-U-monotone}
For every $n\ge1$, $U_n$ is strictly increasing on $[0,1]$.
\end{lemma}
\begin{proof}
For $n=1$, $U_1'(t)=1-t>0$ for $0\le t<1$, so $U_1$ is
strictly increasing on $[0,1]$. If $n\ge2$, then $U_n'(0)=0$ and
\[
U_n'(t)=-\int_0^tU_{n-1}(v)\dd v.
\]
A strictly increasing function of mean zero has negative integral over every proper initial interval. Induction therefore gives $U_n'(t)>0$ for $0<t<1$.
\end{proof}

\begin{lemma}[One sign change of the single-anchor kernel]\label{lem:E-V-sign}
For $n\ge2$, there is a unique $\tau_n\in(0,1)$ such that
\[
V_n(t)>0\quad(0\le t<\tau_n),\qquad
V_n(t)<0\quad(\tau_n<t<1).
\]
\end{lemma}
\begin{proof}
Since $V_n''(t)=6u_n-U_{n-1}(t)$ and $V_n(1)=V_n'(1)=0$,
\[
V_n(t)=\int_t^1(v-t)[6u_n-U_{n-1}(v)]\dd v.
\]
Set $W_n(t)=V_n(t)/(1-t)^2$ and put $v=t+(1-t)y$. Then
\begin{equation}\label{eq:E-W-single}
W_n(t)=\int_0^1y[6u_n-U_{n-1}(t+(1-t)y)]\dd y.
\end{equation}
By Lemma~\ref{lem:E-U-monotone}, $W_n$ is strictly decreasing. Since
\[
\int_0^1(1-t)^2W_n(t)\dd t=\int_0^1V_n(t)\dd t=0,
\]
its weighted mean is zero.  Since $W_n$ is strictly decreasing and
$W_n(1)=-\delta_n/2<0$ by Lemma~\ref{lem:E-delta-positive}, the weighted
mean condition forces $W_n$ to be positive somewhere.  Thus it has
exactly one zero, with positive sign to the left and negative sign to
the right.
\end{proof}

Define the rational moment function
\begin{equation}\label{eq:E-D-def}
D_n(\sigma)=\int_0^1t^\sigma V_n(t)\dd t,\qquad \sigma>-1.
\end{equation}
Using the beta integral and \cref{eq:E-V-expansion},
\begin{equation}\label{eq:E-D-explicit}
D_n(\sigma)=-\frac{\delta_n}{(\sigma+1)_3}
+\sum_{j=2}^{n}\frac{(-1)^ju_{n-j}}{(\sigma+1)_{2j+1}},
\end{equation}
where $(a)_m=a(a+1)\cdots(a+m-1)$. In particular $D_n\in\Q(\sigma)$ and $D_n(0)=0$.
For clarity, let
\[
\mathcal H_0:=0,\qquad
\mathcal H_m:=\sum_{\ell=1}^{m}\frac1\ell\quad(m\ge1)
\]
denote the harmonic numbers, distinguished from the difference
coordinates $H_n$ introduced in Section~3.  Since
\[
\left.\frac{d}{d\sigma}\frac1{(\sigma+1)_m}\right|_{\sigma=0}
=-\frac{\mathcal H_m}{m!},
\]
and $D_n(0)=0$, we obtain
\begin{equation}\label{eq:E-Dprime}
\begin{aligned}
D_n'(0)
&=\int_0^1V_n(t)\log t\dd t\\
&=-\sum_{j=2}^{n}\frac{(-1)^ju_{n-j}}{(2j+1)!}
  (\mathcal H_{2j+1}-\mathcal H_3)\in\Q.
\end{aligned}
\end{equation}

\begin{theorem}[Moment sign and bound]\label{thm:E-D-sign}
For $n\ge2$ and $\sigma>0$,
\begin{equation}\label{eq:E-D-sign-bound}
0<-D_n(\sigma)<\frac{\delta_n}{(\sigma+1)_3},\qquad D_n'(0)<0.
\end{equation}
\end{theorem}
\begin{proof}
Let $\tau_n$ be the unique sign-change point. Since $\int_0^1V_n=0$,
\[
D_n(\sigma)=\int_0^1(t^\sigma-\tau_n^\sigma)V_n(t)\dd t<0.
\]
Differentiating at $\sigma=0$ and using $D_n(0)=0$ gives the
explicit sign identity
\[
\boxed{
D_n'(0)=\int_0^1(\log t-\log\tau_n)V_n(t)\dd t<0.
}
\]
Indeed, the integrand is strictly negative on both $(0,\tau_n)$
and $(\tau_n,1)$ by the one-sign-change property.  Also
$W_n(t)>W_n(1)=-\delta_n/2$ for $t<1$, so
\[
-V_n(t)<\frac{\delta_n}{2}(1-t)^2.
\]
Multiplication by $t^\sigma$ and integration give the upper bound in \cref{eq:E-D-sign-bound}.
\end{proof}

\section{A rational-coefficient series for odd zeta values}
For $0<t\le1$, the sine product yields
\begin{equation}\label{eq:E-L-expand}
L(t)=\log\pi+\log t-\sum_{k=1}^{\infty}\frac{\zetaR(2k)}{k4^k}t^{2k}.
\end{equation}
The power series is absolutely uniformly convergent on $[0,1]$. Substituting it into \cref{eq:E-A-normalized} and using $\int_0^1V_n=0$ gives
\begin{equation}\label{eq:E-zeta-D}
\zetaR(2n+1)=6u_n\pi^{2n-2}A+\pi^{2n}D_n'(0)
-\pi^{2n}\sum_{k=1}^{\infty}\frac{D_n(2k)\zetaR(2k)}{k4^k}.
\end{equation}
Euler's formula transforms this into
\begin{equation}\label{eq:E-zeta-D-B}
\zetaR(2n+1)=6u_n\pi^{2n-2}A+\pi^{2n}D_n'(0)
-\sum_{k=1}^{\infty}\frac{D_n(2k)|B_{2k}|}{2k(2k)!}\pi^{2n+2k}.
\end{equation}
Define
\begin{equation}\label{eq:E-C-def}
C_n(X)=-\frac{(X+1)_{2n+1}}X D_n(X),
\end{equation}
with the removable value at $X=0$. Then
\begin{equation}\label{eq:E-C-polynomial}
C_n(X)=\frac1X\left[\delta_n(X+4)_{2n-2}
-\sum_{j=2}^{n}(-1)^ju_{n-j}(X+2j+2)_{2n-2j}\right]\in\Q[X].
\end{equation}

\begin{theorem}[Properties of the rational polynomial]\label{thm:E-C-props}
For $n\ge2$,
\[
\deg C_n=2n-3,\qquad \lc(C_n)=\delta_n,\qquad C_n(X)>0\quad(X\ge0),
\]
and
\[
C_n(0)=-(2n+1)!D_n'(0),\qquad
D_n(2k)=-\frac{2kC_n(2k)}{(2k+1)_{2n+1}}.
\]
\end{theorem}
\begin{proof}
The expansion of \cref{eq:E-D-explicit} at infinity is
\[
D_n(X)=-\delta_nX^{-3}+6\delta_nX^{-4}+O_n(X^{-5}).
\]
Thus \cref{eq:E-C-def} has degree $2n-3$ and leading coefficient $\delta_n$. Positivity for $X>0$ follows from \cref{thm:E-D-sign}; at zero it follows from $D_n'(0)<0$. The remaining identities follow directly from the definition.
\end{proof}

\begin{theorem}[Ap\'ery-anchored series]\label{thm:E-main-series}
For every $n\ge2$,
\begin{equation}\label{eq:E-main-series}
\boxed{\begin{aligned}
\zetaR(2n+1)={}&6u_n\pi^{2n-2}A-\frac{C_n(0)}{(2n+1)!}\pi^{2n}\\
&+\sum_{k=1}^{\infty}
\frac{C_n(2k)|B_{2k}|}{(2k+2n+1)!}\pi^{2k+2n}.
\end{aligned}}
\end{equation}
Every term in the infinite sum is strictly positive, and every rational coefficient is obtained by finite recurrences and finite rational operations.
\end{theorem}
\begin{proof}
Substitute the identities of \cref{thm:E-C-props} into
\eqref{eq:E-zeta-D-B}.  In particular,
$D_n'(0)=-C_n(0)/(2n+1)!$ and
$D_n(2k)=-2kC_n(2k)/(2k+1)_{2n+1}$.  Since
$(2k)!(2k+1)_{2n+1}=(2k+2n+1)!$, this gives
\eqref{eq:E-main-series}.  The strict positivity of every
series term follows from $C_n(2k)>0$ and $|B_{2k}|>0$.
\end{proof}

\section{Multiplicative Recurrences of Normalized Antisymmetric Taylor--Zeta Ratios and Anchor Elimination for Odd Zeta Values}
\label{sec:odd-taylor-anchor-elimination}

Retain the antisymmetric generating function $G_r(x)=G(rx)$ and its Taylor coefficients $\beta_k$ from Section 3. This section develops two complementary cross-order structures arising from these coefficients. First, after normalization by the corresponding odd zeta values, these coefficients satisfy an exact multiplicative recurrence controlled by the reciprocal scale $r=e/\pi$; we also derive joint recurrences involving the even-part Taylor coefficients. Second, the Ap\'ery single-anchor formula is combined at arbitrary pairs of target orders to eliminate the common lower anchor $A=\zeta(3)$, yielding explicit Bernoulli-series relations between higher odd zeta values.

\subsection{Extraction of the antisymmetric Taylor coefficients}
Retain $r=e/\pi$ and define
\begin{equation}\label{eq:cross-H-def}
H_r(x):=G_r(x)=\sum_{m=1}^{\infty}\left[\log\frac{1+rx/m}{1-rx/m}-\frac{2rx}{m}\right],\qquad |rx|<1,
\end{equation}
where each logarithm is taken on the analytic branch that vanishes at $x=0$. Put $\beta_k=[x^{2k+1}]H_r(x)$ for $k\ge1$.

\begin{lemma}[Extraction of antisymmetric Taylor coefficients]\label{lem:cross-beta}
For $|rx|<1$,
\begin{equation}\label{eq:cross-H-series}
H_r(x)=2\sum_{k=1}^{\infty}\frac{\zetaR(2k+1)}{2k+1}r^{2k+1}x^{2k+1},
\end{equation}
so that
\begin{equation}\label{eq:cross-beta-formula}
\boxed{\beta_k=\frac{2}{2k+1}\zetaR(2k+1)r^{2k+1}.}
\end{equation}
\end{lemma}
\begin{proof}
The odd generating formula in Section 2 gives, for $|y|<1$,
\[
G(y)=2\sum_{k=1}^{\infty}\frac{\zetaR(2k+1)}{2k+1}y^{2k+1}.
\]
Substitute $y=rx$ and use $H_r(x)=G_r(x)=G(rx)$. This gives \eqref{eq:cross-H-series}; coefficient comparison yields \eqref{eq:cross-beta-formula}.
\end{proof}

\subsection{First- and second-order multiplicative recurrences of the normalized antisymmetric Taylor--zeta ratios}
Define
\begin{equation}\label{eq:cross-q-def}
q_k:=\frac{\beta_k}{\zetaR(2k+1)},\qquad k\ge1.
\end{equation}
Then
\begin{equation}\label{eq:cross-q-explicit}
\boxed{q_k=\frac{2}{2k+1}r^{2k+1}.}
\end{equation}

\begin{theorem}[First-order recurrence for the normalized Taylor--zeta ratio]\label{thm:cross-q-first}
For every $k\ge1$,
\begin{equation}\label{eq:adjacent-q-first}
\boxed{q_{k+1}=\frac{2k+1}{2k+3}r^2q_k.}
\end{equation}
Equivalently,
\begin{equation}\label{eq:cross-beta-first}
\boxed{\frac{\beta_{k+1}}{\zetaR(2k+3)}=
\frac{2k+1}{2k+3}\frac{e^2}{\pi^2}
\frac{\beta_k}{\zetaR(2k+1)}.}
\end{equation}
\end{theorem}
\begin{proof}
The explicit formula for $q_k$ gives $q_{k+1}/q_k=((2k+1)/(2k+3))r^2$.
\end{proof}

\begin{corollary}[Geometric recurrence and second-order multiplicative identity]\label{cor:cross-q-second}
If $w_k=(2k+1)q_k/2$, then
\begin{equation}\label{eq:cross-w-rec}
w_k=r^{2k+1},\qquad w_{k+1}=r^2w_k,
\end{equation}
and hence
\begin{equation}\label{eq:adjacent-q-second}
\boxed{(2k+3)^2q_{k+1}^2=(2k+1)(2k+5)q_kq_{k+2}.}
\end{equation}
\end{corollary}
\begin{proof}
The formula for $q_k$ gives $w_k=r^{2k+1}$, so $w_{k+1}^2=w_kw_{k+2}$. Substitution of $w_j=(2j+1)q_j/2$ proves the identity.
\end{proof}

\subsection{A joint recurrence for even- and odd-part Taylor coefficients}
Let $F_e(x)=\log(\sin(ex)/(ex))$ and set
\begin{equation}\label{eq:cross-a-def}
a_n=[x^{2n}]F_e(x).
\end{equation}
The unscaled coefficient in Section 2 is $\alpha_n=[z^{2n}]\log(\sin z/z)$, so $a_n=e^{2n}\alpha_n$. The even-part generating formula gives
\begin{equation}\label{eq:cross-a-r}
\boxed{a_n=-\frac{\zetaR(2n)}n r^{2n}},\qquad
\boxed{r^2=\left(-\frac{na_n}{\zetaR(2n)}\right)^{1/n}},
\end{equation}
where the positive real root is taken.

\begin{theorem}[Joint multiplicative recurrence for even and odd Taylor coefficients]\label{thm:cross-alpha-beta}
For all integers $n,k\ge1$,
\begin{equation}\label{eq:cross-alpha-beta-rec}
\boxed{
\frac{\beta_{k+1}}{\zetaR(2k+3)}
=\frac{2k+1}{2k+3}
\left(-\frac{na_n}{\zetaR(2n)}\right)^{1/n}
\frac{\beta_k}{\zetaR(2k+1)}.}
\end{equation}
\end{theorem}
\begin{proof}
Substitute the expression for $r^2$ into the first-order recurrence.
\end{proof}

Define $d_k^{\mathrm{ev}}=\beta_k/\zetaR(2k)$.
\begin{proposition}[Cross-order recurrence for even-zeta-normalized coefficients]\label{prop:cross-d-rec}
For every $k\ge1$,
\begin{equation}\label{eq:cross-d-rec}
\boxed{\frac{d_{k+1}^{\mathrm{ev}}}{d_k^{\mathrm{ev}}}
=\frac{2k+1}{2k+3}r^2
\frac{\zetaR(2k+3)\zetaR(2k)}{\zetaR(2k+1)\zetaR(2k+2)}.}
\end{equation}
Euler's even-value formula also gives
\begin{equation}\label{eq:cross-even-ratio}
\boxed{\frac{\zetaR(2k+2)}{\zetaR(2k)}
=\frac{4\pi^2|B_{2k+2}|}{(2k+1)(2k+2)|B_{2k}|}.}
\end{equation}
\end{proposition}
\begin{proof}
Use $d_k^{\mathrm{ev}}=q_k\zetaR(2k+1)/\zetaR(2k)$ and the recurrence for $q_k$. The second identity follows by taking the ratio of Euler's formulas at $2k+2$ and $2k$.
\end{proof}

\subsection{Elimination of the common Ap\'ery anchor at arbitrary pairs of orders}
Recall the single-anchor formula from Section 7:
\begin{equation}\label{eq:cross-master}
\zetaR(2n+1)=6u_n\pi^{2n-2}A+\pi^{2n}D_n'(0)
-\pi^{2n}\sum_{j=1}^{\infty}\frac{D_n(2j)\zetaR(2j)}{j4^j},\qquad n\ge2,
\end{equation}
where $A=\zetaR(3)$. For $m,n\ge2$, put
\begin{equation}\label{eq:cross-anchor-diff}
\mathcal D_{m,n}(X)=D_m(X)-\frac{u_m}{u_n}D_n(X).
\end{equation}

\begin{theorem}[Elimination of the common anchor for any two target orders]\label{thm:cross-anchor-elimination}
For all integers $m,n\ge2$,
\begin{equation}\label{eq:cross-general-elimination}
\boxed{
\begin{aligned}
&\zetaR(2m+1)-\frac{u_m}{u_n}\pi^{2(m-n)}\zetaR(2n+1)\\
&=\pi^{2m}\left[\mathcal D_{m,n}'(0)-\sum_{j=1}^{\infty}\frac{\mathcal D_{m,n}(2j)\zetaR(2j)}{j4^j}\right].
\end{aligned}}
\end{equation}
Equivalently,
\begin{equation}\label{eq:cross-general-bernoulli}
\boxed{
\begin{aligned}
&\zetaR(2m+1)-\frac{u_m}{u_n}\pi^{2(m-n)}\zetaR(2n+1)\\
&=\pi^{2m}\left[\mathcal D_{m,n}'(0)-\sum_{j=1}^{\infty}\frac{\mathcal D_{m,n}(2j)|B_{2j}|\pi^{2j}}{2j(2j)!}\right].
\end{aligned}}
\end{equation}
The derivative $\mathcal D_{m,n}'(0)$ is taken with respect to $X$. The common anchor $A$ cancels. For $m=n$ the identity is tautological; for $m\ne n$ it relates distinct target orders.
\end{theorem}
\begin{proof}
Apply the single-anchor formula at orders $m$ and $n$, multiply the latter by $(u_m/u_n)\pi^{2(m-n)}$, and subtract. Both anchor terms are $6u_m\pi^{2m-2}A$ and cancel. Euler's formula gives $\zetaR(2j)/(j4^j)=|B_{2j}|\pi^{2j}/(2j(2j)!)$, proving the Bernoulli form. Finally, the explicit moment formula gives $D_\ell(X)=O_\ell(X^{-3})$ for fixed $\ell\ge2$, so $\mathcal D_{m,n}(2j)=O_{m,n}(j^{-3})$. Since $\zetaR(2j)\le\zetaR(2)$, the series terms are $O_{m,n}(4^{-j}j^{-4})$ and the series converges absolutely.
\end{proof}

\subsection{An explicit anchor-eliminated relation between zeta(5) and zeta(7)}
The rational recurrence for $u_n$ gives $u_2=7/360$, $u_3=31/15120$, and $u_3/u_2=31/294$. The moment functions are
\begin{equation}\label{eq:cross-D2}
D_2(X)=-\frac1{20(X+1)_3}+\frac1{(X+1)_5}=-\frac{X(X+9)}{20(X+1)_5},
\end{equation}
\begin{equation}\label{eq:cross-D3}
D_3(X)=-\frac1{140(X+1)_3}+\frac1{6(X+1)_5}-\frac1{(X+1)_7}.
\end{equation}
Thus $D_2'(0)=-3/800$ and $D_3'(0)=-251/529200$. With $\mathcal E(X)=D_3(X)-(31/294)D_2(X)$, direct common-denominator reduction gives
\begin{equation}\label{eq:cross-E-factor}
\boxed{\mathcal E(X)=-\frac{X(11X^2+220X+1169)}{5880(X+1)(X+3)(X+4)(X+5)(X+6)(X+7)}.}
\end{equation}
In particular, $\mathcal E(X)<0$ for $X>0$ and $\mathcal E'(0)=-167/2116800$.

\begin{theorem}[An explicit Bernoulli-series relation between $\zeta(5)$ and $\zeta(7)$]\label{thm:cross-zeta57}
\begin{equation}\label{eq:cross-zeta57-series}
\boxed{
\begin{aligned}
&\zetaR(7)-\frac{31}{294}\pi^2\zetaR(5)\\
&=\pi^6\left[-\frac{167}{2116800}
+\sum_{j=1}^{\infty}\frac{44j^2+440j+1169}{5880(2j+1)(2j+3)(2j+4)(2j+5)(2j+6)(2j+7)}\frac{|B_{2j}|\pi^{2j}}{(2j)!}\right].
\end{aligned}}
\end{equation}
The Bernoulli series converges absolutely and each term is strictly positive.
\end{theorem}
\begin{proof}
Apply the two-order elimination theorem with $m=3,n=2$. The factorization of $\mathcal E$ gives
\[
-\mathcal E(2j)=\frac{2j(44j^2+440j+1169)}{5880(2j+1)(2j+3)(2j+4)(2j+5)(2j+6)(2j+7)}.
\]
Use $\zetaR(2j)/(j4^j)=|B_{2j}|\pi^{2j}/(2j(2j)!)$ and cancel $2j$. The displayed coefficient polynomial is positive for $j\ge1$, and convergence follows from the general two-order theorem.
\end{proof}

\subsection{Algebraicity of normalized ratios and a scale criterion}
Write $\overline{\mathbb Q}$ for the algebraic numbers in $\mathbb C$.
\begin{theorem}[Algebraicity criterion for the normalized Taylor--zeta ratio]\label{thm:cross-algebraicity}
For each fixed $k\ge1$,
\begin{equation}\label{eq:cross-q-algebraic}
\boxed{q_k\in\overline{\mathbb Q}\quad\Longleftrightarrow\quad r\in\overline{\mathbb Q}.}
\end{equation}
Moreover,
\begin{equation}\label{eq:cross-q-implies-s}
q_k\in\overline{\mathbb Q}\quad\Longrightarrow\quad e+\pi\text{ is transcendental},
\end{equation}
whereas
\begin{equation}\label{eq:cross-s-implies-q}
e+\pi\in\overline{\mathbb Q}\quad\Longrightarrow\quad q_k\text{ is transcendental}.
\end{equation}
\end{theorem}
\begin{proof}
Since $q_k=2r^{2k+1}/(2k+1)$, algebraicity of $r$ implies algebraicity of $q_k$. Conversely, if $q_k$ is algebraic, then $r$ satisfies $T^{2k+1}-(2k+1)q_k/2=0$, a polynomial with algebraic coefficients, so $r$ is algebraic. The identity
\[
  e+\pi=\pi(1+r)
\]
shows that algebraic $r$ implies transcendental $e+\pi$, because
$1+r$ is a nonzero algebraic number and $\pi$ is transcendental.
Conversely, if $e+\pi$ is algebraic, then
$r=(e+\pi)/\pi-1$ is transcendental: otherwise the displayed
identity would make $e+\pi$ transcendental.  Hence $q_k$ is
transcendental as well.
\end{proof}

\subsection{Summary of the section}
This section establishes two related structures. The normalized antisymmetric Taylor coefficients satisfy first- and second-order multiplicative identities, a joint recurrence with the even-part coefficients, and a cross-order recurrence after even-zeta normalization. Separately, for arbitrary $m,n\ge2$, a linear combination eliminates the common $\zeta(3)$ anchor and yields an explicit Bernoulli-series relation. The $\zeta(5)$--$\zeta(7)$ identity is a concrete instance with strictly positive series terms.

\section{Finite enclosures, nesting, and uniform errors}
For $n\ge2$ and $N\ge0$, set
\begin{equation}\label{eq:E-S}
\begin{aligned}
S_{n,N}={}&6u_n\pi^{2n-2}A-\frac{C_n(0)}{(2n+1)!}\pi^{2n}\\
&+\sum_{k=1}^{N}\frac{C_n(2k)|B_{2k}|}{(2k+2n+1)!}\pi^{2k+2n},
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:E-error}
E_{n,N}=\frac{2\delta_n|B_{2N+2}|\pi^{2n+2N+2}}
{3(N+1)(2N+5)!}.
\end{equation}

\begin{theorem}[Strict finite bounds]\label{thm:E-finite-bounds}
For all $n\ge2$ and $N\ge0$,
\begin{equation}\label{eq:E-finite-bounds}
S_{n,N}<\zetaR(2n+1)<S_{n,N}+E_{n,N},
\end{equation}
and both endpoints belong to $\Q[\pi^2,A]$.
\end{theorem}
\begin{proof}
The remainder is positive by \cref{thm:E-D-sign}. Using the moment bound,
\[
0<R_{n,N}<\pi^{2n}\delta_n\sum_{k=N+1}^{\infty}
\frac{\zetaR(2k)}{k4^k(2k+1)_3}.
\]
Bound $\zetaR(2k)\le\zetaR(2N+2)$, $1/k\le1/(N+1)$, and $(2k+1)_3\ge(2N+3)_3$, and sum the geometric tail. Euler's formula then gives exactly $E_{n,N}$.
\end{proof}

\begin{theorem}[Uniformity in the target order]\label{thm:E-uniform}
For every $n\ge2$ and $N\ge0$,
\begin{equation}\label{eq:E-uniform}
0<\zetaR(2n+1)-S_{n,N}<\frac{\pi^4}{72\cdot4^N(N+1)^4}.
\end{equation}
Consequently,
\[
\sup_{n\ge2}|\zetaR(2n+1)-S_{n,N}|=O(4^{-N}N^{-4}).
\]
\end{theorem}
\begin{proof}
The alternating Dirichlet eta function satisfies
\[
\pi^{2n}u_n=2(1-2^{1-2n})\zetaR(2n)<2.
\]
Since $0<\delta_n<u_{n-1}$, we have $\pi^{2n}\delta_n<2\pi^2$. Insert this and $\zetaR(2N+2)\le\pi^2/6$ into the preceding remainder estimate, and use $(2N+3)_3>8(N+1)^3$.
\end{proof}

Let $T_{n,N}=S_{n,N}+E_{n,N}$.
\begin{lemma}[Strict nesting]\label{lem:E-nesting}
For all $n\ge2$ and $N\ge0$,
\[
S_{n,N}<S_{n,N+1}<\zetaR(2n+1)<T_{n,N+1}<T_{n,N}.
\]
\end{lemma}
\begin{proof}
The lower endpoints increase because the series terms are positive. If $M=N+1$, then
\[
S_{n,N+1}-S_{n,N}=\frac{-\pi^{2n}D_n(2M)\zetaR(2M)}{M4^M}<\frac34E_{n,N}.
\]
Also direct simplification gives
\[
\frac{E_{n,N+1}}{E_{n,N}}
=\frac14\frac{\zetaR(2M+2)}{\zetaR(2M)}
\frac{M(2M+1)}{(M+2)(2M+5)}<\frac14.
\]
Thus $T_{n,N+1}<T_{n,N}$; the other inequalities follow from the finite-bound theorem.
\end{proof}

\begin{theorem}[Exact endpoint asymptotics]\label{thm:E-endpoint-asympt}
For fixed $n\ge2$, as $N\to\infty$,
\begin{align}
\zetaR(2n+1)-S_{n,N}&\sim\frac{\pi^{2n}\delta_n}{24\,4^N(N+1)^4},\label{eq:E-lower-asympt}\\
T_{n,N}-\zetaR(2n+1)&\sim\frac{\pi^{2n}\delta_n}{18\,4^N(N+1)^5}.
\label{eq:E-upper-asympt}
\end{align}
\end{theorem}
\begin{proof}
From \cref{eq:E-D-explicit},
\[
-D_n(2k)=\frac{\delta_n}{(2k+1)_3}+O_n(k^{-5})\sim\frac{\delta_n}{8k^3}.
\]
The tail summand is asymptotic to $\pi^{2n}\delta_n/(8\cdot4^kk^4)$, and the tail-to-first-term ratio tends to $4/3$, proving the lower-endpoint asymptotic. For the upper endpoint, put $M=N+1$. A one-order sharper expansion gives
\[
-D_n(2M)=\frac{\delta_n}{(2M+1)_3}-\frac{u_{n-2}}{(2M+1)_5}+O_n(M^{-7}),
\]
so the increment in $S$ divided by $E_{n,M-1}$ is $3/4+O_n(M^{-2})$, while
\[
E_{n,M}/E_{n,M-1}=\frac14(1-4/M+O(M^{-2})).
\]
Hence $T_{n,M-1}-T_{n,M}=E_{n,M-1}M^{-1}(1+O_n(M^{-1}))$. Summing this geometric tail yields \cref{eq:E-upper-asympt}.
\end{proof}

\section{Normalization by finitely many lower odd-zeta anchors}
Fix $p\ge1$ and $n>p$. Define
\begin{equation}\label{eq:E-Vnp}
V_{n,p}(t)=U_n(t)-\sum_{j=1}^{p}c_{n,j}U_j(t),
\end{equation}
where the coefficients are determined by
\begin{equation}\label{eq:E-endpoint-system}
V_{n,p}^{(2\ell)}(1)=0,\qquad \ell=0,\ldots,p-1.
\end{equation}
Odd derivatives vanish automatically. The system is
\begin{equation}\label{eq:E-c-system}
\sum_{j=\max(1,\ell)}^{p}c_{n,j}u_{j-\ell}=u_{n-\ell},
\qquad \ell=0,\ldots,p-1,
\end{equation}
with negative-index $u_q=0$.

\begin{lemma}[Existence, uniqueness, and rationality]\label{lem:E-multi-unique}
The normalization coefficients exist uniquely, and each belongs to $\mathbb Q$.
\end{lemma}
\begin{proof}
The endpoint conditions are equivalent to the square linear system \eqref{eq:E-c-system}. To show that its matrix is invertible, consider a homogeneous solution and put
\[
Q(t)=\sum_{j=1}^{p}a_jU_j(t).
\]
Each $U_j$ is a polynomial of degree $j$ in $y=(1-t)^2$, so $Q$ is a polynomial of degree at most $p$ in $y$. The homogeneous endpoint conditions say that its first $p$ Taylor coefficients at $y=0$ vanish. Hence $Q(t)=c(1-t)^{2p}$ for some constant $c$. Since each $U_j$ has zero mean, $\int_0^1Q(t)\,dt=0$, whereas
\[
\int_0^1(1-t)^{2p}\,dt=\frac1{2p+1}.
\]
Thus $c=0$, so the homogeneous system has only the zero solution. The coefficient matrix is rational; invertibility therefore gives a unique rational solution.
\end{proof}

Let $M_p=(u_{j-\ell})_{0\le\ell\le p-1,\ 1\le j\le p}$, and put $d_p=\det M_p$, with $d_0=1$. Expansion of this Toeplitz--Hessenberg determinant along its first column gives
\[
d_p=\sum_{j=1}^{p}(-1)^{j+1}u_jd_{p-j}.
\]
For $D(x)=\sum_{p\ge0}d_px^p$, this is equivalent to
\[
D(x)\left(\sum_{j=0}^{\infty}(-1)^ju_jx^j\right)=1.
\]
The generating identity \eqref{eq:E-u-gen}, after the formal substitution $z^2=-x$, gives
\[
\sum_{j=0}^{\infty}(-1)^ju_jx^j=\frac{\sqrt{x}}{\sinh\sqrt{x}}.
\]
Consequently,
\[
D(x)=\frac{\sinh\sqrt{x}}{\sqrt{x}}
=\sum_{p=0}^{\infty}\frac{x^p}{(2p+1)!},
\]
and hence
\begin{equation}\label{eq:E-det}
\det M_p=d_p=\frac1{(2p+1)!}.
\end{equation}

Put
\begin{equation}\label{eq:E-b-Delta}
b_{n,p}=c_{n,p},\qquad \Delta_{n,p}=u_{n-p}-b_{n,p}.
\end{equation}
Then
\begin{equation}\label{eq:E-b-int}
b_{n,p}=(2p+1)\int_0^1t^{2p}U_{n-p}(t)\dd t,
\qquad 0<b_{n,p}<u_{n-p},\quad 0<\Delta_{n,p}<u_{n-p}.
\end{equation}
Integrating the $2p$-fold representation
\[
V_{n,p}(t)=\frac{(-1)^p}{(2p-1)!}\int_t^1(v-t)^{2p-1}(U_{n-p}(v)-b_{n,p})\,dv
\]
over $t\in[0,1]$, exchanging the order of integration, and using $\int_0^1V_{n,p}(t)\,dt=0$ yields
\[
\int_0^1v^{2p}(U_{n-p}(v)-b_{n,p})\,dv=0,
\]
which gives the displayed formula for $b_{n,p}$. Since $U_{n-p}$ is strictly increasing and has zero mean,
\[
\int_0^1t^{2p}U_{n-p}(t)\,dt
=\frac12\int_0^1\!\int_0^1
(x^{2p}-y^{2p})(U_{n-p}(x)-U_{n-p}(y))\,dx\,dy>0.
\]
Thus $b_{n,p}>0$. Also $U_{n-p}(t)<u_{n-p}$ for $t<1$, so its weighted average satisfies $b_{n,p}<u_{n-p}$. Therefore $0<\Delta_{n,p}<u_{n-p}$.

Define
\[
W_{n,p}(t)=\frac{(-1)^pV_{n,p}(t)}{(1-t)^{2p}}.
\]
Using
\[
V_{n,p}(t)=\frac{(-1)^p}{(2p-1)!}\int_t^1(v-t)^{2p-1}(U_{n-p}(v)-b_{n,p})\dd v,
\]
one obtains
\begin{equation}\label{eq:E-Wnp}
W_{n,p}(t)=\frac1{(2p-1)!}\int_0^1y^{2p-1}
\bigl(U_{n-p}(t+(1-t)y)-b_{n,p}\bigr)\dd y.
\end{equation}
For every $0\le y<1$, the map $t\mapsto t+(1-t)y$ is strictly increasing. Since $U_{n-p}$ is strictly increasing, the integral representation shows that $W_{n,p}$ is strictly increasing. Letting $t\uparrow1$ gives
\[
W_{n,p}(1)=\frac1{(2p-1)!}\int_0^1y^{2p-1}(u_{n-p}-b_{n,p})\,dy
=\frac{\Delta_{n,p}}{(2p)!}>0.
\]
Moreover, $\int_0^1(1-t)^{2p}W_{n,p}(t)\,dt=(-1)^p\int_0^1V_{n,p}(t)\,dt=0$. A strictly increasing continuous function with zero mean against a strictly positive weight must take both signs. Thus $W_{n,p}(0)<0<W_{n,p}(1)$ and it has exactly one zero $\tau\in(0,1)$.

\begin{theorem}[Multi-anchor moment signs]\label{thm:E-multi-moments}
For $n>p\ge1$ and $\sigma>0$,
\begin{equation}\label{eq:E-multi-sign}
0<(-1)^pD_{n,p}(\sigma)<\frac{\Delta_{n,p}}{(\sigma+1)_{2p+1}},
\qquad (-1)^pD_{n,p}'(0)>0,
\end{equation}
where $D_{n,p}(\sigma)=\int_0^1t^\sigma V_{n,p}(t)\dd t$.
\end{theorem}
\begin{proof}
Let $\tau\in(0,1)$ be the unique zero of $W_{n,p}$. Since
\[
\int_0^1(1-t)^{2p}W_{n,p}(t)\dd t=0,
\]
we may subtract $\tau^\sigma$ inside the moment integral:
\[
(-1)^pD_{n,p}(\sigma)
=\int_0^1(t^\sigma-\tau^\sigma)(1-t)^{2p}W_{n,p}(t)\,dt>0.
\]
The factors $t^\sigma-\tau^\sigma$ and $W_{n,p}(t)$ have the same sign on either side of $\tau$. Differentiating at $\sigma=0$, justified by the integrability of $|\log t|$, gives
\[
(-1)^pD_{n,p}'(0)
=\int_0^1(\log t-\log\tau)(1-t)^{2p}W_{n,p}(t)\,dt>0,
\]
because the two factors again have the same sign. Finally, strict monotonicity gives $W_{n,p}(t)<W_{n,p}(1)=\Delta_{n,p}/(2p)!$ for $t<1$, and therefore
\[
(-1)^pD_{n,p}(\sigma)
<\frac{\Delta_{n,p}}{(2p)!}\int_0^1t^\sigma(1-t)^{2p}\,dt
=\frac{\Delta_{n,p}}{(\sigma+1)_{2p+1}}.
\]
\end{proof}

The explicit rational moment is
\begin{equation}\label{eq:E-Dnp}
D_{n,p}(\sigma)=(-1)^p\frac{\Delta_{n,p}}{(\sigma+1)_{2p+1}}
+\sum_{q=p+1}^{n}\frac{(-1)^qu_{n-q}}{(\sigma+1)_{2q+1}}.
\end{equation}
Consequently,
\begin{equation}\label{eq:E-multi-series}
\begin{aligned}
\zetaR(2n+1)={}&\sum_{j=1}^{p}c_{n,j}\pi^{2n-2j}\zetaR(2j+1)
+\pi^{2n}D_{n,p}'(0)\\
&-\pi^{2n}\sum_{k=1}^{\infty}\frac{D_{n,p}(2k)\zetaR(2k)}{k4^k}.
\end{aligned}
\end{equation}
Define the finite truncation explicitly by
\begin{equation}\label{eq:E-S-multi}
\begin{aligned}
S_{n,p,N}={}&\sum_{j=1}^{p}c_{n,j}\pi^{2n-2j}\zetaR(2j+1)
+\pi^{2n}D_{n,p}'(0)\\
&-\sum_{k=1}^{N}\frac{D_{n,p}(2k)|B_{2k}|}{2k(2k)!}\pi^{2n+2k}.
\end{aligned}
\end{equation}
Set also
\begin{equation}\label{eq:E-E-multi}
E_{n,p,N}=\frac{2\Delta_{n,p}|B_{2N+2}|\pi^{2n+2N+2}}
{3(N+1)(2N+2p+3)!}.
\end{equation}

\begin{theorem}[Multi-anchor uniform enclosure]\label{thm:E-multi-main}
For all $n>p\ge1$ and $N\ge0$,
\begin{equation}\label{eq:E-multi-bound}
0<(-1)^{p+1}\bigl(\zetaR(2n+1)-S_{n,p,N}\bigr)<E_{n,p,N}.
\end{equation}
Moreover,
\begin{equation}\label{eq:E-multi-uniform}
\sup_{n>p}|\zetaR(2n+1)-S_{n,p,N}|
<\frac{\pi^{2p+2}}{9\cdot2^{2p+1}\,4^N(N+1)^{2p+2}},
\end{equation}
and for fixed $n,p$,
\begin{equation}\label{eq:E-multi-asympt}
|\zetaR(2n+1)-S_{n,p,N}|
\sim\frac{\pi^{2n}\Delta_{n,p}}
{3\cdot2^{2p+1}\,4^N(N+1)^{2p+2}}.
\end{equation}
All finite endpoints lie in $\mathscr P_p=\Q[\pi^2,\zeta(3),\ldots,\zeta(2p+1)]$.
\end{theorem}
\begin{proof}
Put $R_{n,p,N}=\zetaR(2n+1)-S_{n,p,N}$. The moment bound gives
\[
0<(-1)^{p+1}R_{n,p,N}
<\pi^{2n}\Delta_{n,p}
\sum_{k=N+1}^{\infty}\frac{\zetaR(2k)}{k4^k(2k+1)_{2p+1}}.
\]
For $k\ge N+1$, use $\zetaR(2k)\le\zetaR(2N+2)$, $1/k\le1/(N+1)$, and $(2k+1)_{2p+1}\ge(2N+3)_{2p+1}$. Summing the geometric tail yields
\[
|R_{n,p,N}|<\frac{\pi^{2n}\Delta_{n,p}\zetaR(2N+2)}
{3\cdot4^N(N+1)(2N+3)_{2p+1}}=E_{n,p,N},
\]
where the equality is Euler's formula for $\zetaR(2N+2)$. Since the coefficients $c_{n,j}$ and $D_{n,p}'(0)$ are rational, and every even zeta value is a rational multiple of an even power of $\pi$, both $S_{n,p,N}$ and $E_{n,p,N}$ belong to $\mathscr P_p$.

For fixed $n,p$, the explicit moment formula gives
\[
(-1)^pD_{n,p}(\sigma)
=\frac{\Delta_{n,p}}{(\sigma+1)_{2p+1}}+O_{n,p}(\sigma^{-2p-3}).
\]
Thus the $k$th summand in the tail is asymptotic to
\[
\frac{\pi^{2n}\Delta_{n,p}}{2^{2p+1}4^kk^{2p+2}}.
\]
The ratio of consecutive tail summands tends to $1/4$, so the tail is asymptotic to $4/3$ times its first summand. This proves \cref{eq:E-multi-asympt}.

For uniformity, $0<\Delta_{n,p}<u_{n-p}$ and $\pi^{2m}u_m<2$ for $m\ge1$ (while $u_0=1<2$), so $\pi^{2n}\Delta_{n,p}<2\pi^{2p}$. Hence for every $n>p$,
\[
|R_{n,p,N}|<\frac{\pi^{2p+2}}
{9\,4^N(N+1)(2N+3)_{2p+1}}
<\frac{\pi^{2p+2}}
{9\cdot2^{2p+1}\,4^N(N+1)^{2p+2}}.
\]
Taking the supremum over $n>p$ gives a value no larger than the first right-hand side, which is strictly smaller than the final claimed bound. This proves the strict supremum inequality in \cref{eq:E-multi-uniform}.
\end{proof}

\begin{corollary}[The single-anchor case is $p=1$]\label{cor:E-multi-p1}
For $p=1$,
\[
c_{n,1}=6u_n,\qquad \Delta_{n,1}=u_{n-1}-6u_n=\delta_n,
\qquad V_{n,1}=V_n,
\]
so $D_{n,1}(\sigma)=D_n(\sigma)$ and $E_{n,1,N}=E_{n,N}$. Thus the single-anchor enclosure is precisely the $p=1$ specialization of the multi-anchor theorem.
\end{corollary}
\begin{proof}
For $p=1$, \cref{eq:E-c-system} reduces to $c_{n,1}u_1=u_n$. Since $u_1=1/6$, we have $c_{n,1}=6u_n$, and hence $V_{n,1}=U_n-6u_nU_1=V_n$ and $\Delta_{n,1}=\delta_n$. Substitution into \cref{eq:E-E-multi}, using $2N+2p+3=2N+5$, gives $E_{n,1,N}=E_{n,N}$.
\end{proof}

\subsection{Corrected endpoints and two-point discrete extrapolation}
For $M=N+1$, put
\begin{equation}\label{eq:E-ab}
\begin{aligned}
\mathsf A_{n,p}(k)&=\frac{\pi^{2n}(-1)^pD_{n,p}(2k)\zetaR(2k)}k,\\
\mathsf B_{n,p}(k)&=\frac{\pi^{2n}\Delta_{n,p}\zetaR(2k)}{k(2k+1)_{2p+1}},\\
\mathsf G_{n,p}(k)&=\mathsf B_{n,p}(k)-\mathsf A_{n,p}(k).
\end{aligned}
\end{equation}
Throughout the difference and extrapolation estimates, $n,p$ are fixed; when no ambiguity can arise, we abbreviate $\mathsf A_{n,p}(k),\mathsf B_{n,p}(k),\mathsf G_{n,p}(k)$ by $\mathsf A(k),\mathsf B(k),\mathsf G(k)$. Then $0<\mathsf A_{n,p}(k)<\mathsf B_{n,p}(k)$ and $E_{n,p,N}=\frac43 4^{-M}\mathsf B_{n,p}(M)$.

For the preliminary one-step endpoint correction, define
\[
C_p^{(1)}=\frac{\zetaR(2)\pi^{2p}}{2^{2p}}
\left(\frac{(p+1)(2p+7)}2+\frac34\right),\qquad
C_p^{(2)}=\frac{\zetaR(2)\pi^{2p+2}}{2^{2p+2}}.
\]
Then, for all $n>p\ge1$ and $k\ge1$,
\begin{align}
0\le \mathsf B_{n,p}(k)-\mathsf B_{n,p}(k+1)&\le C_p^{(1)}k^{-2p-3},\label{eq:E-one-step-decay}\\
0<\mathsf B_{n,p}(k)-\mathsf A_{n,p}(k)&\le C_p^{(2)}k^{-2p-4}.\label{eq:E-one-step-gap}
\end{align}
\begin{proof}
First, $\pi^{2n}\Delta_{n,p}<2\pi^{2p}$, $\zetaR(2k)\le\zetaR(2)$, and $(2k+1)_{2p+1}\ge(2k)^{2p+1}$ give
\begin{equation}\label{eq:E-b-crude}
\mathsf B_{n,p}(k)<\frac{\zetaR(2)\pi^{2p}}{2^{2p}}k^{-2p-2}.
\end{equation}
Write
\[
\frac{\mathsf B_{n,p}(k+1)}{\mathsf B_{n,p}(k)}
=\theta_{p,k}c_k,
\quad
\theta_{p,k}=\frac{2k(2k+1)}{(2k+2p+2)(2k+2p+3)},
\quad c_k=\frac{\zetaR(2k+2)}{\zetaR(2k)}.
\]
Direct simplification gives
\[
1-\theta_{p,k}
=\frac{(p+1)(4k+2p+3)}{(k+p+1)(2k+2p+3)}
\le\frac{2(p+1)}k.
\]
Integral comparison yields
\[
\zetaR(2k)-1\le4^{-k}\left(1+\frac2{2k-1}\right)
\le3\,4^{-k}\le\frac3{4k},
\]
so $1-c_k\le\zetaR(2k)-1\le3/(4k)$. Therefore
\[
1-\theta_{p,k}c_k\le\frac{2p+11/4}{k}.
\]
Combining with \cref{eq:E-b-crude} gives
\[
0<\mathsf B_{n,p}(k)-\mathsf B_{n,p}(k+1)
\le\frac{\zetaR(2)\pi^{2p}}{2^{2p}}
\left(2p+\frac{11}{4}\right)k^{-2p-3}
\le C_p^{(1)}k^{-2p-3},
\]
where the last inequality follows from
\[
\frac{(p+1)(2p+7)}2+\frac34
=2p+\frac{11}{4}+(p+1)\left(p+\frac32\right).
\]

For the gap, the explicit moment formula gives
\[
\mathsf B_{n,p}(k)-\mathsf A_{n,p}(k)
=\frac{\pi^{2n}\zetaR(2k)}k
\sum_{q=p+1}^{n}
\frac{(-1)^{q-p+1}u_{n-q}}{(2k+1)_{2q+1}}.
\]
For $p+1\le q<n$, put $m=n-q\ge1$.  The ratio of two consecutive
positive term magnitudes is
\[
\frac{u_{m-1}/u_m}
     {(2k+2q+2)(2k+2q+3)}.
\]
For $m\ge2$, the identity $u_m=2\eta(2m)/\pi^{2m}$ and the
alternating-series bounds give
\[
\frac{u_{m-1}}{u_m}
=\pi^2\frac{\eta(2m-2)}{\eta(2m)}
<\frac{16\pi^2}{15}<72.
\]
For $m=1$, $u_0/u_1=6<72$.  Since $k\ge1$ and $q\ge p+1\ge2$,
\[
(2k+2q+2)(2k+2q+3)\ge8\cdot9=72.
\]
Thus the positive term magnitudes strictly decrease whenever the
sum has at least two terms.  The finite alternating-sum estimate
therefore gives
\[
0<\mathsf B_{n,p}(k)-\mathsf A_{n,p}(k)
\le\frac{\pi^{2n}u_{n-p-1}\zetaR(2k)}
{k(2k+1)_{2p+3}}.
\]
Equality in this upper bound occurs precisely when $n=p+1$, in
which case the alternating sum consists of a single term.  For
$n\ge p+2$, the upper inequality is strict.

Finally, using
\[
\pi^{2(n-p-1)}u_{n-p-1}<2,
\qquad \zetaR(2k)\le\zetaR(2),
\qquad (2k+1)_{2p+3}\ge(2k)^{2p+3},
\]
where $u_0=1$ covers the case $n=p+1$, we obtain
\[
\begin{aligned}
0<\mathsf B_{n,p}(k)-\mathsf A_{n,p}(k)
&<\frac{2\pi^{2p+2}\zetaR(2)}
        {2^{2p+3}k^{2p+4}}\\
&=C_p^{(2)}k^{-2p-4}.
\end{aligned}
\]
This proves \cref{eq:E-one-step-gap}.
\end{proof}

\begin{theorem}[Uniform one-step corrected-endpoint estimate]\label{thm:E-multi-corrected}
Let $M=N+1$, and put
\[
T_{n,p,N}=S_{n,p,N}+(-1)^{p+1}E_{n,p,N},\qquad
\mathfrak C_p=\frac49C_p^{(1)}+\frac43C_p^{(2)}.
\]
Then
\[
0<|T_{n,p,N}-\zetaR(2n+1)|
\le\mathfrak C_p4^{-(N+1)}(N+1)^{-2p-3}.
\]
\end{theorem}
\begin{proof}
The multi-anchor remainder series and the identity $E_{n,p,N}=\frac43 4^{-M}\mathsf B_{n,p}(M)$ give
\[
|R_{n,p,N}|=4^{-M}\sum_{j=0}^{\infty}4^{-j}\mathsf A_{n,p}(M+j),\qquad
E_{n,p,N}=4^{-M}\sum_{j=0}^{\infty}4^{-j}\mathsf B_{n,p}(M).
\]
Thus
\[
\begin{aligned}
E_{n,p,N}-|R_{n,p,N}|=4^{-M}\sum_{j=0}^{\infty}4^{-j}\big(&\mathsf B_{n,p}(M)-\mathsf B_{n,p}(M+j)\\
&+\mathsf B_{n,p}(M+j)-\mathsf A_{n,p}(M+j)\big).
\end{aligned}
\]
The two estimates in \cref{eq:E-one-step-decay,eq:E-one-step-gap} bound these terms by $C_p^{(1)}jM^{-2p-3}$ and $C_p^{(2)}M^{-2p-4}$. Summing $\sum4^{-j}=4/3$ and $\sum j4^{-j}=4/9$, and using $M\ge1$, gives the claimed estimate. Strict positivity follows from $\mathsf A_{n,p}(k)<\mathsf B_{n,p}(k)$.
\end{proof}

\begin{lemma}[Positive Bernoulli--Beta moment representation]\label{lem:E-beta}
For $n>p\ge1$ and $k\ge1$,
\begin{equation}\label{eq:E-beta-rep}
\mathsf B_{n,p}(k)=\frac{\pi^{2n}\Delta_{n,p}}{(2p+1)!}
\int_0^1z^{k-1}\mathcal K_p(z)\dd z,
\qquad
\mathcal K_p(z)=\sum_{m=1}^{\infty}(1-m\sqrt z)_+^{2p+1}.
\end{equation}
\end{lemma}
\begin{proof}
The beta integral gives
\[
\frac1{k(2k+1)_{2p+1}}
=\frac1{(2p)!}\int_0^1\int_0^1
x^{k-1}t^{2k}(1-t)^{2p}\,dt\,dx.
\]
Insert $\zetaR(2k)=\sum_{m\ge1}m^{-2k}$. All summands are nonnegative, so Tonelli's theorem permits exchanging sums and integrals. For fixed $m,t$, set $z=xt^2/m^2$; then
\[
x^{k-1}\frac{t^{2k}}{m^{2k}}\,dx=z^{k-1}\,dz,
\qquad 0\le z\le t^2/m^2.
\]
The transformed integration region for each fixed $m$ is
\[
0\le t\le1,\qquad 0\le z\le\frac{t^2}{m^2}.
\]
Equivalently, after reversing the order of integration,
\[
0\le z\le\frac1{m^2},\qquad m\sqrt z\le t\le1.
\]
Thus, by Tonelli's theorem,
\[
\begin{aligned}
\mathsf B_{n,p}(k)
&=\frac{\pi^{2n}\Delta_{n,p}}{(2p)!}
\sum_{m=1}^{\infty}\int_0^{1/m^2}z^{k-1}
\int_{m\sqrt z}^{1}(1-t)^{2p}\,dt\,dz\\
&=\frac{\pi^{2n}\Delta_{n,p}}{(2p)!}
\int_0^1z^{k-1}
\sum_{\substack{m\ge1\\m^2z\le1}}
\int_{m\sqrt z}^{1}(1-t)^{2p}\,dt\,dz\\
&=\frac{\pi^{2n}\Delta_{n,p}}{(2p+1)!}
\int_0^1z^{k-1}
\sum_{\substack{m\ge1\\m^2z\le1}}
(1-m\sqrt z)^{2p+1}\,dz\\
&=\frac{\pi^{2n}\Delta_{n,p}}{(2p+1)!}
\int_0^1z^{k-1}
\sum_{m=1}^{\infty}(1-m\sqrt z)_+^{2p+1}\,dz.
\end{aligned}
\]
The support restriction $m^2z\le1$ is essential in the
intermediate integral representation and is absorbed into the
positive-part notation in the last equality.
For $0<z\le1$, at most $z^{-1/2}$ summands are nonzero and each is at most $1$, so $0\le\mathcal K_p(z)\le z^{-1/2}$. Hence $z^{k-1}\mathcal K_p(z)$ is integrable for $k\ge1$. We use the forward second-difference convention
\[
\Delta^2\mathsf B_{n,p}(k):=
\mathsf B_{n,p}(k)-2\mathsf B_{n,p}(k+1)+\mathsf B_{n,p}(k+2).
\]
Applying the same moment representation at $k,k+1,k+2$ gives
\[
\Delta^2\mathsf B_{n,p}(k)
=\frac{\pi^{2n}\Delta_{n,p}}{(2p+1)!}
\int_0^1z^{k-1}(1-z)^2\mathcal K_p(z)\,dz\ge0.
\]
Thus $\mathsf B_{n,p}$ is a positive moment sequence and is discretely convex.
\end{proof}

Define
\[
\gamma_p=2p+\frac{11}{4},\qquad
\Lambda_p=\gamma_p^2+\frac{4p+7}{2},\qquad
C_p^{\mathrm{curv}}=\frac{\zetaR(2)\pi^{2p}}{2^{2p}}\Lambda_p.
\]
The ratio representation above also yields
\begin{equation}\label{eq:E-curvature}
0\le\Delta^2\mathsf B_{n,p}(k)\le C_p^{\mathrm{curv}}k^{-2p-4}.
\end{equation}
\begin{proof}
Write $\mathsf B_{n,p}(k+1)/\mathsf B_{n,p}(k)=\rho_{p,k}=\theta_{p,k}c_k$. Direct algebra gives
\[
1-\theta_{p,k}\le\frac{2(p+1)}k.
\]
Integral comparison yields
\[
\zetaR(2k)-1\le4^{-k}\left(1+\frac2{2k-1}\right)
\le3\,4^{-k}\le\frac3{4k^2},
\]
where the last inequality uses $4^k\ge4k^2$. Since $1-c_k\le\zetaR(2k)-1$,
\[
1-\rho_{p,k}\le\frac{2(p+1)}k+\frac3{4k^2}
\le\frac{\gamma_p}{k}.
\]
Direct subtraction gives
\[
\theta_{p,k+1}-\theta_{p,k}
=\frac{(p+1)(8k^2+8kp+20k+6p+9)}
{(k+p+1)(k+p+2)(2k+2p+3)(2k+2p+5)}.
\]
Put $t=k+p\ge2$. The numerator factor (before the prefactor $p+1$) satisfies
\[
8t^2+29t-(8k^2+8kp+20k+6p+9)
=8kp+9k+8p^2+23p-9>0,
\]
while the denominator is at least $(t+1)^2(2t+3)^2$. Since
\[
2(t+1)^2(2t+3)^2-t^2(8t^2+29t)
=11t^3+74t^2+60t+18>0,
\]
we obtain
\[
0<\theta_{p,k+1}-\theta_{p,k}
\le\frac{2(p+1)}{t^2}
\le\frac{2(p+1)}{k^2}.
\]
Also
\[
|c_{k+1}-c_k|
\le(1-c_k)+(1-c_{k+1})\le\frac3{2k^2}.
\]
Because $0<\theta_{p,k},c_k<1$,
\[
|\rho_{p,k+1}-\rho_{p,k}|
\le|\theta_{p,k+1}-\theta_{p,k}|+|c_{k+1}-c_k|
\le\frac{4p+7}{2k^2}.
\]
Using $\mathsf B(k+1)=\rho_{p,k}\mathsf B(k)$, we find
\[
\begin{aligned}
\frac{\Delta^2\mathsf B_{n,p}(k)}{\mathsf B_{n,p}(k)}
&=1-2\rho_{p,k}+\rho_{p,k}\rho_{p,k+1}\\
&=(1-\rho_{p,k})^2+\rho_{p,k}(\rho_{p,k+1}-\rho_{p,k})\\
&\le\frac{\gamma_p^2+(4p+7)/2}{k^2}
=\frac{\Lambda_p}{k^2}.
\end{aligned}
\]
Nonnegativity follows from the positive-moment representation. The crude estimate \eqref{eq:E-b-crude} now proves \cref{eq:E-curvature}.
\end{proof}
Moreover, with
\[
C_p^{\mathrm{ker}}=\frac{\zetaR(2)\pi^{2p+2}}{2^{2p+2}}=C_p^{(2)},
\]
one has
\begin{equation}\label{eq:E-kernel-gap}
0<\mathsf G_{n,p}(k)=\mathsf B_{n,p}(k)-\mathsf A_{n,p}(k)
<C_p^{\mathrm{ker}}k^{-2p-4}.
\end{equation}
\begin{proof}
Put $m=n-p$ and define $\Omega_{n,p}(t)=W_{n,p}(1)-W_{n,p}(t)\ge0$. By \cref{eq:E-Wnp},
\[
\Omega_{n,p}(t)=\frac1{(2p-1)!}\int_0^1y^{2p-1}
\left[U_m(1)-U_m(t+(1-t)y)\right]dy.
\]
The differential recurrence gives $U_m'(s)=\int_s^1U_{m-1}(v)\,dv$. If $m=1$, then $U_0=1$ and the upper-tail integral is plainly nonnegative. If $m\ge2$, then $U_{m-1}$ is increasing and has mean zero on $[0,1]$, so its upper-tail integral satisfies $\int_s^1U_{m-1}(v)\,dv\ge0$. Also $U_{m-1}(v)\le u_{m-1}$. Hence
\[
0\le U_m(1)-U_m(1-x)\le\frac{u_{m-1}}2x^2.
\]
Taking $x=(1-t)(1-y)$ and using
\[
\int_0^1y^{2p-1}(1-y)^2\,dy
=\frac{2(2p-1)!}{(2p+2)!}
\]
gives
\[
0\le\Omega_{n,p}(t)\le\frac{u_{n-p-1}}{(2p+2)!}(1-t)^2.
\]
Since $W_{n,p}(1)=\Delta_{n,p}/(2p)!$, the beta integral yields
\[
\begin{aligned}
\mathsf G_{n,p}(k)
&=\frac{\pi^{2n}\zetaR(2k)}k
\int_0^1t^{2k}(1-t)^{2p}\Omega_{n,p}(t)\,dt\\
&\le\frac{\pi^{2n}u_{n-p-1}\zetaR(2k)}
{k(2k+1)_{2p+3}}.
\end{aligned}
\]
Now use $\pi^{2(n-p-1)}u_{n-p-1}<2$ (with $u_0=1$), $\zetaR(2k)\le\zetaR(2)$, and $(2k+1)_{2p+3}\ge(2k)^{2p+3}$. This proves the stated $C_p^{\mathrm{ker}}$ bound. Strict positivity follows from $\Omega_{n,p}(t)>0$ for $t<1$, by strict increase of $W_{n,p}$.
\end{proof}

\begin{theorem}[Two-point discrete extrapolation]\label{thm:E-two-point}
Let $M=N+1$ and define
\begin{equation}\label{eq:E-two-point-tail}
\widehat R_{n,p,N}=4^{-M}\left[\frac89\mathsf B_{n,p}(M)+\frac49\mathsf B_{n,p}(M+1)\right],
\qquad
\widehat T_{n,p,N}=S_{n,p,N}+(-1)^{p+1}\widehat R_{n,p,N}.
\end{equation}
Put
\[
\mathfrak F_p=\frac4{27}C_p^{\mathrm{curv}}+\frac43C_p^{\mathrm{ker}}.
\]
Then for all $n>p\ge1$ and $N\ge0$,
\begin{equation}\label{eq:E-two-point-error}
|\zetaR(2n+1)-\widehat T_{n,p,N}|
<\mathfrak F_p4^{-(N+1)}(N+1)^{-2p-4}.
\end{equation}
The center and error radius belong to $\mathscr P_p$.
\end{theorem}
\begin{proof}
Set $q=1/4$ and
\[
Q_M=\sum_{j=0}^{\infty}4^{-j}
\bigl[\mathsf B(M+j)-\mathsf B(M)-j(\mathsf B(M+1)-\mathsf B(M))\bigr].
\]
For each $z\in[0,1]$,
\[
\sum_{j=0}^{\infty}4^{-j}(z^j-1-j(z-1))
=\frac{(1-z)^2}{9(1-z/4)}\le\frac4{27}(1-z)^2.
\]
Integrating against the positive moment kernel gives
\[
0\le Q_M\le\frac4{27}\Delta^2\mathsf B_{n,p}(M)
\le\frac4{27}C_p^{\mathrm{curv}}M^{-2p-4}.
\]
Also, by \cref{eq:E-kernel-gap},
\[
0<G_M:=\sum_{j=0}^{\infty}4^{-j}\mathsf G_{n,p}(M+j)
\le\frac43C_p^{\mathrm{ker}}M^{-2p-4}.
\]
The weighted linear polynomial has the exact sum
\[
\begin{aligned}
&\sum_{j=0}^{\infty}4^{-j}
\bigl[\mathsf B(M)+j(\mathsf B(M+1)-\mathsf B(M))\bigr]\\
&\qquad=\frac43\mathsf B(M)+\frac49(\mathsf B(M+1)-\mathsf B(M))\\
&\qquad=\frac89\mathsf B(M)+\frac49\mathsf B(M+1).
\end{aligned}
\]
Thus $4^M\widehat R_{n,p,N}$ equals this sum, and the definition of $Q_M$ gives
\[
\sum_{j=0}^{\infty}4^{-j}\mathsf B(M+j)
=4^M\widehat R_{n,p,N}+Q_M.
\]
Since $\mathsf A_{n,p}=\mathsf B_{n,p}-\mathsf G_{n,p}$ and
\[
|R_{n,p,N}|=4^{-M}\sum_{j=0}^{\infty}4^{-j}\mathsf A_{n,p}(M+j),
\]
we obtain the exact identity
\[
\widehat R_{n,p,N}-|R_{n,p,N}|=4^{-M}(G_M-Q_M).
\]
Consequently,
\[
\left|\widehat R_{n,p,N}-|R_{n,p,N}|\right|
\le4^{-M}(G_M+Q_M)
<\mathfrak F_p4^{-M}M^{-2p-4},
\]
which proves \cref{eq:E-two-point-error}. The center and the radius are in $\mathscr P_p$, since all coefficients are rational and each even zeta value is a rational multiple of an even power of $\pi$.
\end{proof}

\begin{corollary}[Explicit two-sided interval]
If $\widehat E_{p,N}=\mathfrak F_p4^{-(N+1)}(N+1)^{-2p-4}$, then
\[
\widehat T_{n,p,N}-\widehat E_{p,N}
<\zetaR(2n+1)<
\widehat T_{n,p,N}+\widehat E_{p,N}.
\]
Both endpoints belong to $\mathscr P_p$, uniformly for all $n>p$.
\end{corollary}

\begin{theorem}[Endpoint cancellation is optimal in the prescribed affine space]\label{thm:E-optimality}
For fixed $n>p\ge1$, in the affine space
\[
U_n+\operatorname{span}_{\R}\{U_1,\ldots,U_p\},
\]
there is a unique polynomial whose zero at $t=1$ has order at least $2p$. Its order is exactly $2p$; in particular, no other choice in this affine space produces a residual kernel of order $O((1-t)^{2p+2})$.
\end{theorem}
\begin{proof}
Uniqueness follows from Lemma~\ref{lem:E-multi-unique}. Moreover,
\[
V_{n,p}^{(2p)}(1)=(-1)^p\Delta_{n,p}\ne0,
\]
so the order is exactly $2p$. Any higher-order cancellation would satisfy the same first $p$ endpoint conditions and hence coincide with this unique polynomial, a contradiction.
\end{proof}


\section{Arbitrary anchors and strict Toeplitz minors}
\label{sec:arbitrary-anchors}

The consecutive-anchor construction of Section~10 can be extended to any
strictly increasing list of lower odd-zeta indices.  Fix integers
\[
  1\le i_1<\cdots<i_p<n,
  \qquad I=(i_1,\ldots,i_p),
  \qquad J=(i_1,\ldots,i_p,n).
\]
Throughout Sections 11--14 write $Z_j=\zetaR(2j+1)$.  Define
\begin{equation}\label{eq:A-VI}
  V_I(t)=U_n(t)-\sum_{j=1}^p c_{I,j}U_{i_j}(t),
\end{equation}
where the coefficients are required to satisfy
\begin{equation}\label{eq:A-normalization-system}
  \sum_{j=1}^p c_{I,j}u_{i_j-q}=u_{n-q},
  \qquad 0\le q<p,
\end{equation}
with $u_r=0$ for $r<0$.
These equations are exactly the conditions
$V_I^{(2q)}(1)=0$ for $0\le q<p$.

For a strictly increasing list of nonnegative integers
$K=(k_1,\ldots,k_s)$, set
\begin{equation}\label{eq:A-determinant}
  \mathfrak d(K)=\det\bigl(u_{k_j-q}\bigr)_
  {\substack{0\le q<s\\1\le j\le s}},
  \qquad \mathfrak d(\varnothing)=1.
\end{equation}

\begin{lemma}[Strict positivity of the required Toeplitz minors]
\label{lem:A-positive-minors}
For every strictly increasing list $K$ of nonnegative integers,
\[
  \mathfrak d(K)>0.
\]
\end{lemma}
\begin{proof}
Euler's sine product and the generating identity in
\cref{eq:E-u-gen} give, for $|x|<\pi^2$,
\[
  \sum_{j=0}^{\infty}u_jx^j
  =\frac{\sqrt{x}}{\sin\sqrt{x}}
  =\prod_{m=1}^{\infty}
    \left(1-\frac{x}{\pi^2m^2}\right)^{-1}.
\]
Put $a_m=(\pi^2m^2)^{-1}$.  For $a>0$ define
\[
  T(a)_{ij}=\begin{cases}a^{j-i},&j\ge i,\\0,&j<i,\end{cases}
  \qquad i,j\ge0.
\]
For increasing row and column lists
$R=(r_1,\ldots,r_s)$ and $C=(c_1,\ldots,c_s)$,
\[
  \det T(a)_{R,C}
  =a^{\sum_jc_j-\sum_ir_i}
    \det\bigl(\mathbf 1_{\{r_i\le c_j\}}\bigr)_{i,j=1}^s.
\]
The columns of the indicator matrix are nested initial strings of
ones.  In any square submatrix of size $s$, let $\ell_j$ be the
number of initial ones in column $j$.  The integers $\ell_j$ are
nondecreasing.  If one is zero or two are equal, the determinant is
zero; otherwise they must be $1,2,\ldots,s$, in which case the
matrix is upper triangular with diagonal entries $1$.  Thus every
such determinant is either $0$ or $1$, so every finite minor of
$T(a)$ is nonnegative.
Moreover, if
\[
  r_1\le c_1<r_2\le c_2<\cdots<r_s\le c_s,
\]
then the indicator matrix is upper triangular with diagonal entries
$1$, and the minor is strictly positive.

The coefficient matrix of
$\prod_{m=1}^L(1-a_mx)^{-1}$ is
$T(a_1)\cdots T(a_L)$.  Fix
$K=(k_1,\ldots,k_s)$ and take $L\ge s$.  In the
Cauchy--Binet expansion of the minor with initial row set
$I^{(0)}=(0,1,\ldots,s-1)$ and final column set $K$, use the
intermediate sets
\[
  I^{(r)}=(0,1,\ldots,s-r-1,k_{s-r+1},\ldots,k_s),
  \qquad 1\le r\le s,
\]
where the initial string is empty when $r=s$, and set
$I^{(r)}=K$ for $r>s$.  Since $k_j\ge j-1$ and the $k_j$ are
strictly increasing, each transition
$I^{(r-1)}\to I^{(r)}$ satisfies the interlacing inequalities
above.  Its corresponding minor of $T(a_r)$ is therefore strictly
positive.  For $r>s$, the minor from $K$ to itself is $1$.
Thus this one Cauchy--Binet term equals
\[
  \prod_{r=1}^{s}
  a_r^{\,\sum_{j=1}^{s} I_j^{(r)}-\sum_{j=1}^{s} I_j^{(r-1)}}>0,
\]
independently of $L\ge s$.  All other terms are nonnegative, so the
finite-product minor is bounded below by this fixed positive number.

The products converge locally uniformly for $|x|<\pi^2$; hence
each fixed coefficient converges to $u_j$, and the fixed minor
converges to $\mathfrak d(K)$.  The positive lower bound survives
this limit, proving $\mathfrak d(K)>0$.
\end{proof}

\begin{theorem}[Arbitrary-anchor normalization]
\label{thm:A-arbitrary-normalization}
The system \eqref{eq:A-normalization-system} has a unique rational
solution.  Moreover,
\begin{equation}\label{eq:A-c-sign}
  c_{I,j}=(-1)^{p-j}
  \frac{\mathfrak d(i_1,\ldots,\widehat{i_j},\ldots,i_p,n)}
       {\mathfrak d(I)},
  \qquad 1\le j\le p,
\end{equation}
where the hat means that the indicated index is omitted.  In particular,
\[
  (-1)^{p-j}c_{I,j}>0.
\]
If
\begin{equation}\label{eq:A-Delta}
  \Delta_I=u_{n-p}-\sum_{j=1}^pc_{I,j}u_{i_j-p},
\end{equation}
then
\begin{equation}\label{eq:A-Delta-ratio}
  \Delta_I=\frac{\mathfrak d(i_1,\ldots,i_p,n)}
                 {\mathfrak d(I)}>0,
  \qquad V_I^{(2p)}(1)=(-1)^p\Delta_I.
\end{equation}
Thus the zero of $V_I$ at $t=1$ has order exactly $2p$.
\end{theorem}
\begin{proof}
The coefficient matrix of \eqref{eq:A-normalization-system} is the
matrix defining $\mathfrak d(I)$, which is positive by
Lemma~\ref{lem:A-positive-minors}.  Cramer's rule gives the unique rational
solution and the determinant formula \eqref{eq:A-c-sign}; the sign is
the sign of the $p-j$ column exchanges needed to move the replacement
column to its ordered position.

In the $(p+1)\times(p+1)$ determinant $\mathfrak d(I,n)$, subtract
from the last column the linear combination of the first $p$ columns
specified by \cref{eq:A-normalization-system}.  The first $p$ entries
of the last column become zero, and its final entry is $\Delta_I$.
Expansion along this column proves the determinant ratio in
\cref{eq:A-Delta-ratio}.  The endpoint Taylor expansion
\eqref{eq:E-U-expansion} then gives
$V_I^{(2p)}(1)=(-1)^p\Delta_I\ne0$.
\end{proof}

Define the rational moment function
\begin{equation}\label{eq:A-DI}
  D_I(\sigma)=\int_0^1t^\sigma V_I(t)\,\dd t,
  \qquad \sigma>-1.
\end{equation}
The beta integral and \cref{eq:E-U-expansion} give
\begin{equation}\label{eq:A-DI-rational}
  D_I(\sigma)=\sum_{q=p}^{n}
  \frac{(-1)^q\left(u_{n-q}-\sum_{j=1}^pc_{I,j}u_{i_j-q}\right)}
       {(\sigma+1)_{2q+1}}.
\end{equation}
The terms with $0\le q<p$ vanish by the normalization
conditions in \cref{eq:A-normalization-system}.
For $q=p$, the expression in parentheses is precisely
$\Delta_I>0$, so the first nonzero term, including its sign, is
\[
  \frac{(-1)^p\Delta_I}{(\sigma+1)_{2p+1}}.
\]
In particular, for fixed target and anchor indices,
\[
  D_I(\sigma)
  =\frac{(-1)^p\Delta_I}{(\sigma+1)_{2p+1}}
   +O_{n,I}\bigl(\sigma^{-2p-3}\bigr)
  \qquad(\sigma\to+\infty).
\]
Moreover, $D_I$ is a rational function with rational
coefficients, and $D_I(0)=0$ follows from
$\int_0^1V_I(t)\,\dd t=0$.

\section{Normalized primitives, strict comparison, and anchor selection}
\label{sec:primitive-comparison}

To distinguish the primitives used here from the earlier function
$F_n(t)=\int_0^tU_n(v)\,\dd v$, define
\begin{equation}\label{eq:A-primitive}
  \mathscr F_j(x)=\int_{1-x}^{1}U_j(t)\,\dd t,
  \qquad 0\le x\le1.
\end{equation}
Then $\mathscr F_0(x)=x$, and for $j\ge1$,
\[
  \mathscr F_j(0)=\mathscr F_j(1)=0,
  \qquad \mathscr F_j''=-\mathscr F_{j-1}.
\]
Furthermore, \cref{eq:E-U-expansion} gives
\begin{equation}\label{eq:A-primitive-expansion}
  \mathscr F_j(x)=\sum_{q=0}^{j}
  \frac{(-1)^qu_{j-q}}{(2q+1)!}x^{2q+1}.
\end{equation}

For a nonzero odd polynomial $f$, let
\[
  \nu(f)=\frac{\operatorname{ord}_0(f)-1}{2}
        +N_{(0,1)}(f),
\]
where interior zeros are counted with multiplicity.

\begin{lemma}[Rolle zero count]
\label{lem:A-rolle-count}
If $f$ is odd and $f''\not\equiv0$, then
$\nu(f'')\ge\nu(f)-1$.  If in addition $f(1)=0$, then
$\nu(f'')\ge\nu(f)$.
\end{lemma}
\begin{proof}
Write $\operatorname{ord}_0(f)=2h+1$ and let
$b=N_{(0,1)}(f)$, with multiplicity.  We first record the
multiplicity form of Rolle's theorem used below.  If a polynomial
$g$ has interior zeros of total multiplicity $B$, then $g'$ has at
least $B-1$ interior zeros.  If $g(0)=0$, it has at least $B$;
if $g(0)=g(1)=0$, it has at least $B+1$.  Indeed, differentiation
retains $m_i-1$ zeros at each interior zero of multiplicity $m_i$,
and Rolle's theorem supplies one zero in each gap between successive
distinct zeros.  A zero at the left endpoint supplies the first gap,
and a zero at the right endpoint supplies the last gap.

Let $b_1=N_{(0,1)}(f')$, again counted with multiplicity.
Since $f(0)=0$, the preceding count applied to $f$ gives
$b_1\ge b$ in general and $b_1\ge b+1$ when $f(1)=0$.
If $h\ge1$, then $f'(0)=0$ of order $2h$.  Applying the
same multiplicity count to $f'$ (which need not be odd) shows that
$f''$ has at least $b_1$ interior zeros.  Also $f''$ has a zero
at the origin of exact order $2h-1$.  Consequently
\[
  \nu(f'')\ge h-1+b_1,
\]
which is at least $\nu(f)-1$ in general and at least $\nu(f)$
when $f(1)=0$.

If $h=0$, then $f'(0)\ne0$.  Rolle's theorem applied to the
$b_1$ interior zeros of $f'$ gives at least
$\max\{b_1-1,0\}$ interior zeros of $f''$.  Since $f''$ is odd,
it has a zero at the origin of order at least one.  Thus
\[
  \nu(f'')\ge\max\{b_1-1,0\}.
\]
Using $b_1\ge b$ gives at least $b-1=\nu(f)-1$ in general;
using $b_1\ge b+1$ when $f(1)=0$ gives at least
$b=\nu(f)$.  This proves both assertions.
\end{proof}

\begin{theorem}[Zero bound for the primitive family]
\label{thm:A-zero-bound}
If $0\le j_1<\cdots<j_s$ and
\[
  f=\sum_{a=1}^{s}b_a\mathscr F_{j_a}\not\equiv0,
\]
then $\nu(f)\le s-1$.
\end{theorem}
\begin{proof}
Delete zero coefficients and induct on the number $s$ of nonzero
terms.  The identity
\[
  \mathscr F_j^{(2r)}=(-1)^r\mathscr F_{j-r},
  \qquad 0\le r\le j,
\]
follows by iterating $\mathscr F_j''=-\mathscr F_{j-1}$.

For $s=1$, repeated second differentiation reduces a nonzero
multiple of $\mathscr F_j$ to a nonzero multiple of
$\mathscr F_0(x)=x$.  Before the last differentiation, the index
is positive and the polynomial vanishes at $1$.  The second part
of Lemma~\ref{lem:A-rolle-count} therefore shows that $\nu$ cannot
decrease.  Hence $\nu(f)=0$.

Suppose $s>1$ and write $j_1<\cdots<j_s$ with all coefficients
nonzero.  If $j_1>0$, set $g=(-1)^{j_1}f^{(2j_1)}$.  At every
preceding stage all indices remain positive, so the corresponding
polynomial vanishes at $1$; repeated use of the second part of
Lemma~\ref{lem:A-rolle-count} gives $\nu(f)\le\nu(g)$.  If $j_1=0$,
set $g=f$, so the same inequality is equality.  The iterated
recurrence gives the exact identity
\[
  g=b_1\mathscr F_0+
    \sum_{a=2}^s b_a\mathscr F_{j_a-j_1}.
\]
One more second derivative removes the $\mathscr F_0$ term:
\[
  g''=-\sum_{a=2}^s b_a\mathscr F_{j_a-j_1-1}.
\]
The remaining indices are distinct and nonnegative.  The
polynomials $\mathscr F_j$ have distinct degrees $2j+1$ and
nonzero leading coefficients, so $g''$ is nonzero and has exactly
$s-1$ nonzero terms.  The first part of
Lemma~\ref{lem:A-rolle-count} and the induction hypothesis now give
\[
  \nu(f)\le\nu(g)\le\nu(g'')+1\le s-1.
\]
\end{proof}

For any strictly increasing list of positive integers
\[
  J=(j_0,\ldots,j_r),\qquad r:=|J|-1\ge0,
\]
define $\mathscr H_J$ as the unique element of
\[
  \operatorname{span}_{\mathbb R}
  \{\mathscr F_{j_0},\ldots,\mathscr F_{j_r}\}
\]
satisfying
\begin{equation}\label{eq:A-H-normalization}
  \mathscr H_J(x)=\frac{x^{2r+1}}{(2r+1)!}
  +O(x^{2r+3})\qquad(x\to0).
\end{equation}
Writing
$\mathscr H_J=\sum_{a=0}^{r}h_a(J)\mathscr F_{j_a}$, the
normalization equations are
\[
  \sum_{a=0}^{r}h_a(J)u_{j_a-q}=0,
  \qquad 0\le q<r,
\]
and
\[
  \sum_{a=0}^{r}h_a(J)u_{j_a-r}=(-1)^r.
\]
The coefficient matrix is the $(r+1)\times(r+1)$ matrix defining
$\mathfrak d(J)$, which is strictly positive by
Lemma~\ref{lem:A-positive-minors}.  Cramer's rule therefore gives
\begin{equation}\label{eq:A-H-coefficients}
  \boxed{
  h_a(J)=(-1)^a
  \frac{\mathfrak d(j_0,\ldots,\widehat{j_a},\ldots,j_r)}
       {\mathfrak d(J)},
  \qquad 0\le a\le r.
  }
\end{equation}
In particular, $\operatorname{sgn}(h_a(J))=(-1)^a$.
The case $r=0$ is included, with
$\mathfrak d(\varnothing)=1$.

\begin{theorem}[Strict positivity and coefficient signs]
\label{thm:A-H-positive}
For every strictly increasing positive list $J$,
\[
  \mathscr H_J(x)>0,\qquad 0<x<1.
\]
If $\mathscr H_J=\sum_{a=0}^{r}h_a(J)\mathscr F_{j_a}$, then
$\operatorname{sgn}(h_a(J))=(-1)^a$.
\end{theorem}
\begin{proof}
The normalization equations above and the expansion
\eqref{eq:A-primitive-expansion} show that the first $r$ odd
Taylor coefficients vanish and the coefficient of
$x^{2r+1}/(2r+1)!$ is one.  Hence
$\nu(\mathscr H_J)\ge r$.  Since $\mathscr H_J$ is a nonzero
linear combination of $r+1$ distinct primitive polynomials,
\cref{thm:A-zero-bound} gives
$\nu(\mathscr H_J)\le r$.  Thus it has no zero in $(0,1)$.
Its leading Taylor coefficient at the origin is positive, so
$\mathscr H_J(x)>0$ on $(0,1)$.  The coefficient signs follow
from \cref{eq:A-H-coefficients} and strict positivity of the minors.
\end{proof}

For the special list $J=(i_1,\ldots,i_p,n)$ of length $p+1$,
the normalization is equivalently expressed by
\begin{equation}\label{eq:A-H-V}
  \mathscr H_J(x)=\frac{(-1)^p}{\Delta_I}
  \left(\mathscr F_n(x)-\sum_{j=1}^pc_{I,j}\mathscr F_{i_j}(x)\right).
\end{equation}
\begin{theorem}[Strict index comparison]
\label{thm:A-H-comparison}
If $J=(j_0,\ldots,j_p)$ and $K=(k_0,\ldots,k_p)$ are strictly
increasing positive lists with $J\le K$ coordinatewise and $J\ne K$,
then
\[
  \mathscr H_J(x)>\mathscr H_K(x),\qquad 0<x<1.
\]
\end{theorem}
\begin{proof}
First change only one index, say $j_a$ to $k_a>j_a$, while
preserving the order.  Let $L$ be the ordered union of the two
lists; it has $p+2$ elements.  The difference
$D=\mathscr H_J-\mathscr H_K$ belongs to the span indexed by $L$.  Since both
normalized primitives have the same coefficients at
$x,x^3,\ldots,x^{2p+1}$, these $p+1$ odd Taylor coefficients of
$D$ vanish.  Writing $L=(\ell_0,\ldots,\ell_{p+1})$, the
coefficient of $x^{2q+1}$ in $\mathscr F_{\ell_j}$ is
$(-1)^q u_{\ell_j-q}/(2q+1)!$.  Multiplying the equation
corresponding to each coefficient of $x^{2q+1}$ by
$(-1)^q(2q+1)!$, for $0\le q\le p$, gives the row-normalized
$(p+1)\times(p+2)$ matrix
\[
  \bigl(u_{\ell_j-q}\bigr)_{0\le q\le p,\;0\le j\le p+1}.
\]
Every maximal minor of this row-normalized matrix is a strictly
positive determinant of the form
$\mathfrak d(L\setminus\{\ell_j\})$ by
Lemma~\ref{lem:A-positive-minors}.  Since the row scalings are
nonzero, the original homogeneous system has the same nullspace
and full row rank.  Its nullspace is therefore one-dimensional.
The normalized primitive $\mathscr H_L$ for the list $L$ lies in
that nullspace, so $D=c\mathscr H_L$ for some real scalar $c$.

Use zero-based positions $a=0,\ldots,p$.  The old index $j_a$
remains in position $a$ in $L$.  Its coefficient in $\mathscr H_K$ is
zero, while its coefficient in $\mathscr H_J$ and in $\mathscr H_L$ both have sign
$(-1)^a$ by \cref{eq:A-H-coefficients}.  Hence $c>0$, and
$\mathscr H_J-\mathscr H_K=c\mathscr H_L>0$ on $(0,1)$.

For general $J\le K$, raise the coordinates successively from
right to left.  At each step the order remains strict, and each
nontrivial raise gives a strict decrease.  Chaining these
inequalities proves the theorem.
\end{proof}

\begin{theorem}[Comparison of the unscaled anchor kernels]
\label{thm:A-raw-comparison}
For a fixed target $n$ and fixed $p$, if $I\le K$ coordinatewise
and $I\ne K$, then
\[
  \mathcal U_I(x)>\mathcal U_K(x)>0,
  \qquad 0<x<1,
  \qquad \Delta_I>\Delta_K,
\]
where $\mathcal U_I=\Delta_I\mathscr H_J$.
\end{theorem}
\begin{proof}
It is enough first to raise one anchor, say $i_a$, to $k_a>i_a$
without changing the order.  Let $L$ be the ordered union of the
old and new anchor lists; it has $p+1$ elements.  Since the common
target term cancels,
$\mathcal U_I-\mathcal U_K$ belongs to the span indexed by $L$.
Both kernels have zero coefficients at
$x,x^3,\ldots,x^{2p-1}$, so their difference satisfies these same
$p$ homogeneous conditions.  Writing $L=(\ell_0,\ldots,\ell_p)$,
the coefficient of $x^{2q+1}$ in $\mathscr F_{\ell_j}$ is
$(-1)^q u_{\ell_j-q}/(2q+1)!$.  Multiplying the equation
corresponding to each coefficient of $x^{2q+1}$ by
$(-1)^q(2q+1)!$, for $0\le q<p$, gives the row-normalized
$p\times(p+1)$ matrix
\[
  \bigl(u_{\ell_j-q}\bigr)_{0\le q<p,\;0\le j\le p}.
\]
Every maximal minor of this row-normalized matrix is strictly
positive by Lemma~\ref{lem:A-positive-minors}.  Thus the
row-normalized matrix has rank $p$.  Since the row scalings are
nonzero, the original homogeneous system has the same rank and
nullspace.  Its nullspace is one-dimensional and is generated by
the normalized primitive $\mathscr H_L$ for the list $L$.  Thus
\[
  \mathcal U_I-\mathcal U_K=c\mathscr H_L.
\]

The coefficient of the old index $i_a$ in $\mathcal U_I$ is
$(-1)^{p+1}c_{I,a}$.  By \cref{eq:A-c-sign}, its sign is
$(-1)^{a-1}$.  The old index occupies position $a-1$ in $L$,
so its coefficient in $\mathscr H_L$ has the same sign by
\cref{eq:A-H-coefficients}.  It is absent from $\mathcal U_K$;
therefore $c>0$.  Since
\[
  \mathcal U_I(x)=\Delta_I\frac{x^{2p+1}}{(2p+1)!}
                  +O(x^{2p+3}),
\]
the coefficient of $x^{2p+1}/(2p+1)!$ in the difference is
exactly $\Delta_I-\Delta_K$.  The coefficient of that same term
in $\mathscr H_L$ is $1$, so
\[
  \boxed{c=\Delta_I-\Delta_K>0.}
\]
Positivity of $\mathscr H_L$ then gives
$\mathcal U_I>\mathcal U_K>0$ on $(0,1)$.
Raising coordinates from right to left proves the general case.
\end{proof}

For the initial consecutive list $I_0=(1,\ldots,p)$, the
normalization agrees with Section~10, so
$\Delta_{I_0}=\Delta_{n,p}$.  The strict raw-kernel comparison
therefore yields the bound used in the uniform estimates:
\begin{equation}\label{eq:A-Delta-uniform}
  0<\Delta_I\le\Delta_{I_0}=\Delta_{n,p}<u_{n-p},
  \qquad \pi^{2(n-p)}\Delta_I<2.
\end{equation}

Put $d=2p+1$ and define the two comparison functions
\begin{equation}\label{eq:A-H-envelopes}
  \mathscr H_p^+(x)=\frac{x^d(1-x^2)}{d!},
  \qquad
  \mathscr H_p^-(x)=\frac{2^p}{d!\pi^d}
  \sin(\pi x)(1-\cos(\pi x))^p.
\end{equation}

\begin{theorem}[Sharp primitive envelopes]
\label{thm:A-H-envelope}
For every strictly increasing positive list $J$ of length $p+1$,
\begin{equation}\label{eq:A-H-envelope-bound}
  \mathscr H_p^-(x)<\mathscr H_J(x)\le \mathscr H_p^+(x),
  \qquad 0<x<1.
\end{equation}
Equality in the upper bound holds exactly for
$J=(1,2,\ldots,p+1)$.  The lower envelope is the limit of
$\mathscr H_{J_q}$ for $J_q=(q,q+1,\ldots,q+p)$ as $q\to\infty$.
\end{theorem}
\begin{proof}
The list $J_0=(1,2,\ldots,p+1)$ is coordinatewise minimal.
Each primitive $\mathscr F_j$ is odd: by the Bernoulli reflection
identity, $U_j(1-s)$ is even in $s$, and
$\mathscr F_j(x)=\int_0^xU_j(1-s)\,\dd s$.  Hence
$\mathscr H_{J_0}$ is odd.  It has degree at most $2p+3$, a zero
of order at least $2p+1$ at $x=0$ with coefficient of
$x^{2p+1}$ equal to $1/(2p+1)!$, and vanishes at $x=1$.
Oddness forces the quotient by $x^{2p+1}$ to be an even polynomial
of degree at most two.  The prescribed leading coefficient and
$x=1$ endpoint value therefore determine it uniquely as
\[
  \mathscr H_p^+(x)=\frac{x^{2p+1}(1-x^2)}{(2p+1)!}.
\]
The upper bound and its equality case follow from
\cref{thm:A-H-comparison}.

We prove the lower limit in $C^{2p+1}[0,1]$.  Integrating the
cosine expansion of $U_j$ gives
\[
  \mathscr F_j(x)=2\sum_{m=1}^{\infty}
  \frac{(-1)^{m+1}\sin(m\pi x)}{(m\pi)^{2j+1}}.
\]
Set
\begin{equation}\label{eq:A-spectral-data}
  \lambda_m=\frac1{(m\pi)^2},\qquad
  v_m(x)=\frac{2(-1)^{m+1}}{m\pi}\sin(m\pi x).
\end{equation}
Then
\[
  \mathscr F_j(x)=\sum_{m=1}^{\infty}\lambda_m^jv_m(x),
  \qquad j\ge1.
\]
For each $1\le m\le p+1$, let $P_m\in\mathbb R[X]$ be the
unique Lagrange interpolation polynomial of degree at most $p$
satisfying the explicit conditions
\begin{equation}\label{eq:A-lagrange-filter}
  P_m(\lambda_r)=\delta_{mr},\qquad 1\le r\le p+1.
\end{equation}
Define
\[
  g_{q,m}=\lambda_m^{-q}\sum_{a=0}^{p}
       [X^a]P_m(X)\,\mathscr F_{q+a}.
\]
Expanding the series and using the interpolation conditions yields
\[
  g_{q,m}=v_m+\sum_{r=p+2}^{\infty}
       \left(\frac{\lambda_r}{\lambda_m}\right)^q
       P_m(\lambda_r)v_r.
\]
For $0\le h\le2p+1$,
$\|v_r^{(h)}\|_\infty\le C_p r^{2p}$, and
$P_m$ is bounded on $[0,\lambda_1]$.  Since $m\le p+1$,
\[
  \left\|g_{q,m}-v_m\right\|_{C^{2p+1}}
  \le C_p\sum_{r=p+2}^{\infty}
       r^{2p}\left(\frac{p+1}{r}\right)^{2q}.
\]
For every $q\ge p+1$, the summands are dominated by a constant
multiple of $r^{-2}$, because
$r^{2p}((p+1)/r)^{2(p+1)}=(p+1)^{2p+2}r^{-2}$.
Each fixed summand tends to zero as $q\to\infty$.  Dominated
convergence therefore proves
\[
  g_{q,m}\longrightarrow v_m
  \quad\text{in }C^{2p+1}[0,1].
\]

The polynomials $g_{q,1},\ldots,g_{q,p+1}$ form a basis of
$\operatorname{span}\{\mathscr F_q,\ldots,\mathscr F_{q+p}\}$,
since their coefficient matrix is a nonzero diagonal scaling of
the inverse Vandermonde matrix at the distinct nodes
$\lambda_1,\ldots,\lambda_{p+1}$.  Form the $(p+1)\times(p+1)$
Taylor matrix
\[
  M_q=\bigl([x^{2r+1}]g_{q,m}(x)\bigr)_{0\le r\le p,
                                      1\le m\le p+1}.
\]
The $C^{2p+1}$ convergence shows that $M_q$ converges to
\[
  M_\infty=\bigl([x^{2r+1}]v_m(x)\bigr)_{r,m}.
\]
Its entries are
\[
  [x^{2r+1}]v_m(x)
  =\frac{2(-1)^{m+r+1}(m\pi)^{2r}}{(2r+1)!}.
\]
After nonzero row and column factors are removed, $M_\infty$ is
the Vandermonde matrix with nodes $1^2,2^2,\ldots,(p+1)^2$.
It is therefore invertible.  For all sufficiently large $q$, $M_q$
is invertible and $M_q^{-1}\to M_\infty^{-1}$.  The coefficient
vectors of the normalized primitives $\mathscr H_{J_q}$ consequently
converge to the unique vector that annihilates the first $p$
odd Taylor coefficients and makes the coefficient of
$x^{2p+1}$ equal to $1/(2p+1)!$ in the limiting span
$\operatorname{span}\{v_1,\ldots,v_{p+1}\}$.

Using the elementary fact that $\sin(m\theta)/\sin\theta$ is a polynomial of degree $m-1$ in $\cos\theta$, this
limiting span consists of $\sin(\pi x)$ times polynomials of
degree at most $p$ in $\cos(\pi x)$.  A member with a zero of
order $2p+1$ at the origin must therefore be a constant multiple
of $\sin(\pi x)(1-\cos(\pi x))^p$.  Since
\[
  \sin(\pi x)(1-\cos(\pi x))^p
  =\frac{\pi^{2p+1}}{2^p}x^{2p+1}
    +O(x^{2p+3}),
\]
matching the prescribed leading coefficient identifies the limit
as
\[
  \mathscr H_p^-(x)=\frac{2^p}{(2p+1)!\pi^{2p+1}}
      \sin(\pi x)(1-\cos(\pi x))^p.
\]

Finally, $J_q=(q,q+1,\ldots,q+p)$ is strictly increasing
coordinatewise with $q$.  By \cref{thm:A-H-comparison},
$\mathscr H_{J_q}(x)>\mathscr H_{J_{q+1}}(x)$ for every $0<x<1$.  Since the
sequence converges to $\mathscr H_p^-$, each finite term lies strictly
above that limit.  For any fixed list $J$, choose $q$ so large
that $J\le J_q$ and $J\ne J_q$; another application of strict
index comparison gives $\mathscr H_J>\mathscr H_{J_q}>\mathscr H_p^-$.  This proves the
lower bound and the asserted sharp limiting property.
\end{proof}

\begin{theorem}[Arbitrary-anchor moment signs]
\label{thm:A-arbitrary-moments}
For $\sigma>0$,
\begin{equation}\label{eq:A-DI-integral}
  (-1)^pD_I(\sigma)=
  \sigma\Delta_I\int_0^1t^{\sigma-1}\mathscr H_J(1-t)\,\dd t,
\end{equation}
and consequently
\begin{equation}\label{eq:A-DI-sign}
  0<(-1)^pD_I(\sigma)
  <\frac{\Delta_I}{(\sigma+1)_{2p+1}},
  \qquad (-1)^pD_I'(0)>0.
\end{equation}
\end{theorem}
\begin{proof}
Let $P_I(t)=\int_t^1V_I(v)\,\dd v$.  By
\cref{eq:A-H-V},
$(-1)^pP_I(t)=\Delta_I\mathscr H_J(1-t)$.  Integration by parts in
\cref{eq:A-DI} gives
$D_I(\sigma)=\sigma\int_0^1t^{\sigma-1}P_I(t)\,\dd t$,
which proves \cref{eq:A-DI-integral}.  The lower bound follows from
$\mathscr H_J>0$.  The upper bound follows from
$\mathscr H_J(x)<x^{2p+1}/(2p+1)!$ and the beta integral.  Dividing
\cref{eq:A-DI-integral} by $\sigma$ and letting $\sigma\downarrow0$
justifies the derivative formula
\[
  (-1)^pD_I'(0)=\Delta_I\int_0^1\frac{\mathscr H_J(1-t)}t\,\dd t>0.
\]
The integral converges because $\mathscr H_J(1-t)=O(t)$ near $t=0$.
\end{proof}

Define the finite approximation
\begin{equation}\label{eq:A-SIN}
\begin{aligned}
  S_{I,N}={}&\sum_{j=1}^pc_{I,j}\pi^{2n-2i_j}\zetaR(2i_j+1)
  +\pi^{2n}D_I'(0)\\
  &-\sum_{k=1}^{N}
  \frac{D_I(2k)|B_{2k}|\pi^{2n+2k}}{2k(2k)!},
\end{aligned}
\end{equation}
and put
\begin{equation}\label{eq:A-EIN}
  E_{I,N}=\frac{2\Delta_I|B_{2N+2}|\pi^{2n+2N+2}}
  {3(N+1)(2N+2p+3)!}.
\end{equation}

\begin{theorem}[Arbitrary-anchor strict enclosures and optimal selection]
\label{thm:A-nearest-anchor}
For all admissible $n,I,N$,
\begin{equation}\label{eq:A-remainder-sign}
  0<(-1)^{p+1}\bigl(Z_n-S_{I,N}\bigr)<E_{I,N}.
\end{equation}
All finite endpoints belong to
$\mathbb Q[\pi^2,Z_{i_1},\ldots,Z_{i_p}]$.
For fixed $n,p,N$ and exact anchor inputs, the nearest-anchor list
$I_*=(n-p,\ldots,n-1)$ uniquely minimizes $|Z_n-S_{I,N}|$,
whereas $I_0=(1,\ldots,p)$ uniquely maximizes it.
\end{theorem}
\begin{proof}
The extraction formula of Section~5, applied to $V_I$, gives
\[
  Z_n=\sum_{j=1}^pc_{I,j}\pi^{2n-2i_j}Z_{i_j}
      +\pi^{2n}D_I'(0)
      -\pi^{2n}\sum_{k=1}^{\infty}
        \frac{D_I(2k)\zetaR(2k)}{k4^k}.
\]
Thus the remainder after truncation is the tail of this series.
Use \cref{eq:A-DI-sign}, the monotonicity of $\zetaR(2k)$, and
\[
  \sum_{k=N+1}^{\infty}4^{-k}=
  \frac{4^{-N}}3
\]
to obtain the bound in \cref{eq:A-remainder-sign}; Euler's formula
for $\zetaR(2N+2)$ gives exactly \cref{eq:A-EIN}.  Rationality of
$c_{I,j}$ and $D_I'(0)$ and Euler's even-value formula give the
claimed ring membership.

For the optimality statement, define
$\mathcal U_I(x)=\Delta_I\mathscr H_J(x)$.  By
\cref{thm:A-raw-comparison}, if $I\le K$ coordinatewise and $I\ne K$,
then $\mathcal U_I(x)>\mathcal U_K(x)$ on $(0,1)$.  The identity
\eqref{eq:A-DI-integral} therefore gives
$(-1)^pD_I(\sigma)>(-1)^pD_K(\sigma)$ for every $\sigma>0$.
Termwise comparison of the positive tail terms shows that the
absolute remainder is strictly decreasing as the anchors are
raised coordinatewise.  Every admissible list satisfies
$I_0\le I\le I_*$, which proves both extremal statements.
\end{proof}

\section{Actual Hausdorff moments and signed extrapolation of arbitrary order}
\label{sec:actual-moments}

Put $d=2p+1$ and define, for $k\ge1$,
\begin{equation}\label{eq:A-ak}
  a_I(k)=\frac{\pi^{2n}(-1)^pD_I(2k)\zetaR(2k)}k.
\end{equation}
By \cref{eq:A-DI-sign}, $a_I(k)>0$.  The exact tail from
\cref{thm:A-nearest-anchor} is
\[
  |Z_n-S_{I,N}|=\sum_{k=M}^{\infty}4^{-k}a_I(k),
  \qquad M=N+1.
\]

\begin{theorem}[Actual Hausdorff moment representation]
\label{thm:A-actual-moment}
Let
\begin{equation}\label{eq:A-w-density}
  w_I(z)=\pi^{2n}\Delta_I
  \sum_{\substack{m\ge1\\m^2z\le1}}
  \mathscr H_J(1-m\sqrt z),
  \qquad 0<z<1.
\end{equation}
Then $w_I\in L^1(0,1)$, $w_I(z)>0$ for $0<z<1$, and
\begin{equation}\label{eq:A-actual-moment}
  a_I(k)=\int_0^1z^{k-1}w_I(z)\,\dd z.
\end{equation}
\end{theorem}
\begin{proof}
From \cref{eq:A-DI-integral},
\[
  a_I(k)=2\pi^{2n}\Delta_I
  \sum_{m=1}^{\infty}\int_0^1
  \frac{t^{2k-1}}{m^{2k}}\mathscr H_J(1-t)\,\dd t.
\]
All terms are nonnegative.  In the $m$th integral set
$z=t^2/m^2$; then
$z^{k-1}\dd z=2t^{2k-1}m^{-2k}\dd t$.
Tonelli's theorem gives \cref{eq:A-actual-moment} and
\cref{eq:A-w-density}.  Since $\mathscr H_J(x)\le x^d/d!\le1/d!$
and at most $z^{-1/2}$ terms occur,
\[
  0\le w_I(z)\le\frac{\pi^{2n}\Delta_I}{d!}z^{-1/2},
\]
which proves integrability.  The $m=1$ term is strictly positive
for $0<z<1$.
\end{proof}

For a sequence $f(k)$ define the forward difference
\[
  \nabla f(k)=f(k)-f(k+1),
  \qquad
  \nabla^jf(k)=\sum_{h=0}^{j}(-1)^h\binom jh f(k+h).
\]
Then \cref{eq:A-actual-moment} gives
\begin{equation}\label{eq:A-positive-differences}
  \nabla^ja_I(k)=\int_0^1z^{k-1}(1-z)^jw_I(z)\,\dd z>0.
\end{equation}
In particular, the actual coefficient sequence is strictly completely
monotone.

\begin{lemma}[Uniform endpoint asymptotics]
\label{lem:A-difference-asymptotic}
Let $D=d+1=2p+2$.  For fixed $p,j$,
\begin{equation}\label{eq:A-difference-asymptotic}
  \nabla^ja_I(k)=
  \frac{\pi^{2n}\Delta_I}{2^d}(D)_j
  k^{-D-j}\left(1+O_{p,j}(k^{-1})\right),
\end{equation}
uniformly over admissible targets and anchor lists.
\end{lemma}
\begin{proof}
The two primitive envelopes in \cref{thm:A-H-envelope} imply
\[
  \mathscr H_J(x)=\frac{x^d}{d!}\bigl(1+O_p(x^2)\bigr)
\]
uniformly as $x\downarrow0$.  For $z>1/4$, only $m=1$ occurs
in \cref{eq:A-w-density}.  The endpoint variable satisfies
\[
  1-\sqrt z=\frac{1-z}{1+\sqrt z}
  \sim\frac{1-z}{2}\qquad(z\uparrow1).
\]
Using the uniform primitive expansion gives the explicit density
asymptotic
\begin{equation}\label{eq:A-w-endpoint-asymptotic}
  w_I(z)=\frac{\pi^{2n}\Delta_I}{2^dd!}
  (1-z)^d\bigl(1+O_p(1-z)\bigr)
  \qquad(z\uparrow1).
\end{equation}
The contribution from $0<z\le1/2$ is exponentially small in $k$,
using the integrable bound in the preceding theorem.  Integrating the
endpoint expansion against $z^{k-1}(1-z)^j$ and using the beta
integral proves \cref{eq:A-difference-asymptotic}.
\end{proof}

For $\ell\ge0$, define
\begin{equation}\label{eq:A-extrapolation-correction}
  \mathcal A_{I,N}^{[\ell]}=
  \frac43\,4^{-M}\sum_{j=0}^{\ell-1}
  \frac{(-1)^j}{3^j}\nabla^ja_I(M),
\end{equation}
where the sum is empty when $\ell=0$, and put
\begin{equation}\label{eq:A-extrapolant}
  X_{I,N}^{[\ell]}=S_{I,N}+(-1)^{p+1}\mathcal A_{I,N}^{[\ell]}.
\end{equation}

\begin{theorem}[Exact signed extrapolation remainder]
\label{thm:A-arbitrary-extrapolation}
For every integer $\ell\ge0$,
\begin{equation}\label{eq:A-extrapolation-remainder}
\begin{aligned}
  (-1)^\ell\bigl(|Z_n-S_{I,N}|-\mathcal A_{I,N}^{[\ell]}\bigr)
  =\frac{4^{-M}}{3^\ell}
  \int_0^1\frac{z^{M-1}(1-z)^\ell}{1-z/4}
  w_I(z)\,\dd z>0.
\end{aligned}
\end{equation}
Consequently,
\[
  (-1)^{p+1+\ell}(Z_n-X_{I,N}^{[\ell]})>0,
\]
and
\begin{equation}\label{eq:A-extrapolation-bound}
  0<|Z_n-X_{I,N}^{[\ell]}|
  <\frac{4^{1-M}}{3^{\ell+1}}\nabla^\ell a_I(M).
\end{equation}
Every finite extrapolant belongs to
$\mathbb Q[\pi^2,Z_{i_1},\ldots,Z_{i_p}]$.
\end{theorem}
\begin{proof}
The moment representation gives
\[
  |Z_n-S_{I,N}|=4^{-M}\int_0^1
  \frac{z^{M-1}}{1-z/4}w_I(z)\,\dd z.
\]
Use the finite geometric identity
\[
  \frac1{1-z/4}=\frac43\sum_{j=0}^{\ell-1}
  \frac{(-1)^j(1-z)^j}{3^j}
  +\frac{(-1)^\ell(1-z)^\ell}
        {3^\ell(1-z/4)}.
\]
Substitution and \cref{eq:A-positive-differences} give
\cref{eq:A-extrapolation-remainder}.  The bound follows from
$1/(1-z/4)<4/3$.  Euler's formula shows that each finite
coefficient $4^{-k}a_I(k)$ is a rational multiple of
$\pi^{2n+2k}|B_{2k}|/(2k(2k)!)$; hence every finite extrapolant
lies in the stated ring.
\end{proof}

\begin{theorem}[Strict nesting and uniform leading order]
\label{thm:A-extrapolation-nesting}
For every $h\ge0$,
\[
  \mathcal A_{I,N}^{[2h]}<\mathcal A_{I,N}^{[2h+2]}
  <|Z_n-S_{I,N}|<\mathcal A_{I,N}^{[2h+3]}
  <\mathcal A_{I,N}^{[2h+1]}.
\]
For fixed $p,\ell$, uniformly over admissible $n,I$,
\begin{equation}\label{eq:A-extrapolation-uniform}
\begin{aligned}
  (-1)^{p+1+\ell}(Z_n-X_{I,N}^{[\ell]})
  ={}&\frac{\pi^{2n}\Delta_I(D)_\ell}
  {3^{\ell+1}2^d4^NM^{D+\ell}}\\
  &\times\left(1+O_{p,\ell}(M^{-1})\right),
  \qquad M=N+1.
\end{aligned}
\end{equation}
In particular,
\[
  \sup_{n,I}|Z_n-X_{I,N}^{[\ell]}|
  =O_{p,\ell}\bigl(4^{-N}(N+1)^{-2p-\ell-2}\bigr).
\]
\end{theorem}
\begin{proof}
The exact remainder formula shows that even orders lie below the true
absolute tail and odd orders above it.  Direct subtraction gives
\[
  \mathcal A^{[\ell+2]}-\mathcal A^{[\ell]}
  =\frac43\,4^{-M}\frac{(-1)^\ell}{3^\ell}
  \left(\nabla^\ell a_I(M)-\frac13\nabla^{\ell+1}a_I(M)\right),
\]
whose bracket is positive by \cref{eq:A-positive-differences},
since its moment integrand has the additional factor $(2+z)/3$.
This proves strict nesting.  The leading asymptotic follows from
Lemma~\ref{lem:A-difference-asymptotic} in
\cref{eq:A-extrapolation-remainder}, using
$(1-z/4)^{-1}=4/3+O(1-z)$ near $z=1$.
For an explicit finite uniform bound, note that every nonzero
$x_m=(1-m\sqrt z)_+$ satisfies
\[
  0\le x_m\le 1-\sqrt z
  =\frac{1-z}{1+\sqrt z}\le1-z.
\]
There are at most $z^{-1/2}$ nonzero terms and
$\mathscr H_J(x)\le x^d/d!$.  Hence
\[
  w_I(z)\le\frac{\pi^{2n}\Delta_I}{d!}
             z^{-1/2}(1-z)^d.
\]
Combining this with \cref{eq:A-Delta-uniform} gives
\[
\begin{aligned}
  |Z_n-X_{I,N}^{[\ell]}|
  &<\frac{4^{1-M}}{3^{\ell+1}}\nabla^\ell a_I(M)\\
  &\le\frac{2\pi^{2p}}{3^{\ell+1}d!\,4^N}
       B\!\left(N+\frac12,d+\ell+1\right),
       \qquad M=N+1.
\end{aligned}
\]
Here $B(\cdot,\cdot)$ is Euler's beta function.  Since
$B(N+1/2,d+\ell+1)=O_{p,\ell}(N^{-d-\ell-1})$,
this explicit estimate implies the stated uniform order.
\end{proof}

\section{Auxiliary moments and strict two-sided two-point extrapolation}
\label{sec:auxiliary-two-point}

Retain $d=2p+1$ and define
\begin{equation}\label{eq:A-b-sequence}
  b_I(k)=\frac{\pi^{2n}\Delta_I\zetaR(2k)}
  {k(2k+1)_d},
  \qquad g_I(k)=b_I(k)-a_I(k).
\end{equation}
The sequence $b_I$ is an auxiliary positive-moment majorant; it is
distinct from the endpoint coefficient $b_{n,p}$ in Section~10.

\begin{lemma}[Auxiliary Hausdorff moment representation]
\label{lem:A-auxiliary-moment}
Let
\begin{equation}\label{eq:A-v-density}
  v_I(z)=\frac{\pi^{2n}\Delta_I}{d!}
  \sum_{\substack{m\ge1\\m^2z\le1}}(1-m\sqrt z)^d.
\end{equation}
Then
\[
  b_I(k)=\int_0^1z^{k-1}v_I(z)\,\dd z,
  \qquad 0<w_I(z)<v_I(z)\quad(0<z<1).
\]
In particular, $a_I,b_I,g_I$ have strictly positive forward
finite differences of every order.
\end{lemma}
\begin{proof}
For each $m$, the substitution $z=t^2/m^2$ and the beta integral give
\[
  \int_0^{1/m^2}z^{k-1}(1-m\sqrt z)^d\,\dd z
  =\frac{d!}{k(2k+1)_d}\,m^{-2k}.
\]
Summing over $m$ proves the moment representation.  The upper
primitive envelope in \cref{thm:A-H-envelope} gives
$\mathscr H_J(x)<x^d/d!$ for $0<x<1$, so termwise comparison of
\cref{eq:A-w-density,eq:A-v-density} yields $w_I<v_I$.
The $m=1$ term makes both inequalities strict for $0<z<1$.
Their moment differences prove the final assertion.
\end{proof}

\begin{lemma}[A discrete power-sum inequality]
\label{lem:A-discrete-power}
For an integer $d\ge3$ and $0<y<1$, put
\[
  \Sigma_j(y)=\sum_{m\ge1}(1-my)_+^j.
\]
Then
\begin{equation}\label{eq:A-discrete-power}
  \frac{\Sigma_{d+2}(y)}{\Sigma_d(y)}>
  \frac12(1-y)^2.
\end{equation}
\end{lemma}
\begin{proof}
Set $a=1-y$, $h=y/a$, and
$S_q(h)=\sum_{j\ge0}(1-jh)_+^q$.  Then
$\Sigma_q(y)=a^qS_q(h)$.  Monotone integral comparison gives
\[
  S_d(h)\le1+\frac1{h(d+1)}.
\]
Since $f(x)=(1-hx)_+^{d+2}$ is convex and compactly supported,
the trapezoidal inequality gives
\[
  S_{d+2}(h)\ge\frac12+\frac1{h(d+3)}.
\]
Because $d>1$, we have $1/(d+3)>1/(2(d+1))$, and hence
\[
  S_{d+2}(h)
  \ge\frac12+\frac1{h(d+3)}
  >\frac12\left(1+\frac1{h(d+1)}\right)
  \ge\frac12 S_d(h).
\]
This proves the claim.
\end{proof}

Put $\kappa_p=(p+2)\pi^2/12$.
\begin{theorem}[Quantitative density gap]
\label{thm:A-density-gap}
For $0<z<1$,
\begin{equation}\label{eq:A-density-gap}
  \frac18(1-z)^2v_I(z)<v_I(z)-w_I(z)
  <\kappa_p(1-z)^2v_I(z).
\end{equation}
Consequently,
\begin{equation}\label{eq:A-moment-gap}
  \frac18\nabla^2b_I(k)<g_I(k)
  <\kappa_p\nabla^2b_I(k).
\end{equation}
\end{theorem}
\begin{proof}
Write explicitly
\[
  y:=\sqrt z,\qquad x_m:=(1-my)_+=(1-m\sqrt z)_+.
\]
For every nonzero term,
\[
  0<x_m\le1-y=\frac{1-z}{1+\sqrt z}\le1-z.
\]
The upper envelope $\mathscr H_J(x)\le x^d(1-x^2)/d!$ gives
$x^d/d!-\mathscr H_J(x)\ge x^{d+2}/d!$.  Thus
\[
  \frac{v_I-w_I}{v_I}
  \ge\frac{\Sigma_{d+2}(y)}{\Sigma_d(y)}
  >\frac12(1-y)^2
  =\frac{(1-z)^2}{2(1+\sqrt z)^2}
  \ge\frac18(1-z)^2,
\]
where Lemma~\ref{lem:A-discrete-power} was used.

For the other direction, the lower envelope can be written as
\[
  \mathscr H_p^-(x)=\frac{x^d}{d!}
  \operatorname{sinc}(\pi x)
  \operatorname{sinc}^{2p}(\pi x/2),
\]
where $\operatorname{sinc}(u)=\sin(u)/u$ and
$\operatorname{sinc}(0)=1$.  For $0\le u\le\pi$,
$0\le\operatorname{sinc}(u)\le1$ and
$1-\operatorname{sinc}(u)\le u^2/6$.  The elementary inequality
$1-ab^{2p}\le(1-a)+2p(1-b)$ for $a,b\in[0,1]$
therefore gives, with $\kappa_p=(p+2)\pi^2/12$, for $0<x<1$,
\[
  0\le\frac{x^d}{d!}-\mathscr H_J(x)
  <\kappa_p\frac{x^{d+2}}{d!}.
\]
The strict inequality uses $\mathscr H_J(x)>\mathscr H_p^-(x)$;
the sinc estimate supplies the non-strict bound for the lower
envelope itself.  Since every nonzero $x_m\le1-z$, we have
$x_m^{d+2}\le(1-z)^2x_m^d$.  The $m=1$ term is nonzero for
$0<z<1$, so summing proves the strict upper density bound.
Integrating against $z^{k-1}$ proves
\cref{eq:A-moment-gap}.
\end{proof}

Define the actual and auxiliary two-point corrections by
\begin{align}
  \mathcal A_{I,N}^{[2]}&=4^{-M}
  \left(\frac89a_I(M)+\frac49a_I(M+1)\right),
  \label{eq:A-actual-two-point}\\
  \mathcal B_{I,N}^{[2]}&=4^{-M}
  \left(\frac89b_I(M)+\frac49b_I(M+1)\right),
  \label{eq:A-aux-two-point}
\end{align}
and set
\begin{equation}\label{eq:A-two-point-Y}
  X_{I,N}^{[2]}=S_{I,N}+(-1)^{p+1}\mathcal A_{I,N}^{[2]},
  \qquad
  Y_{I,N}^{[2]}=S_{I,N}+(-1)^{p+1}\mathcal B_{I,N}^{[2]}.
\end{equation}

\begin{theorem}[Strict two-sided two-point extrapolation]
\label{thm:A-two-sided}
For every admissible $n,I,N$,
\begin{equation}\label{eq:A-two-sided-tail}
  0<\mathcal A_{I,N}^{[2]}
  <|Z_n-S_{I,N}|<\mathcal B_{I,N}^{[2]}
  <E_{I,N}.
\end{equation}
For odd $p$ the endpoints are ordered as
\[
  S_{I,N}<X_{I,N}^{[2]}<Z_n<Y_{I,N}^{[2]}<S_{I,N}+E_{I,N}.
\]
For even $p$ they are ordered as
\[
  S_{I,N}-E_{I,N}<Y_{I,N}^{[2]}<Z_n
  <X_{I,N}^{[2]}<S_{I,N}.
\]
Both extrapolated endpoints belong to
$\mathbb Q[\pi^2,Z_{i_1},\ldots,Z_{i_p}]$.
\end{theorem}
\begin{proof}
The case $\ell=2$ of \cref{thm:A-arbitrary-extrapolation}
gives $0<\mathcal A_{I,N}^{[2]}<|Z_n-S_{I,N}|$.
Using the moment densities in Theorem~\ref{thm:A-actual-moment} and Lemma~\ref{lem:A-auxiliary-moment},
\[
\begin{aligned}
  \mathcal B_{I,N}^{[2]}-|Z_n-S_{I,N}|
  =4^{-M}\int_0^1\frac{z^{M-1}}{1-z/4}
  \left(v_I-w_I-\frac19(1-z)^2v_I\right)\dd z.
\end{aligned}
\]
This identity follows from
\[
  \frac1{1-z/4}-\left(\frac89+\frac49z\right)
  =\frac{(1-z)^2}{9(1-z/4)}.
\]
The lower density bound in \cref{eq:A-density-gap} and
$1/8>1/9$ make the integral strictly positive.  Finally,
$b_I(M+1)<b_I(M)$, so
\[
  \mathcal B_{I,N}^{[2]}<\frac43\,4^{-M}b_I(M)=E_{I,N}.
\]
The endpoint ordering follows from the sign law in
\cref{eq:A-remainder-sign}; ring membership follows from Euler's
formula for the even zeta values.  The two endpoint errors also have
explicit uniform bounds.  From the case $\ell=2$ of
\cref{thm:A-arbitrary-extrapolation},
\[
  0<|Z_n-X_{I,N}^{[2]}|
  <\frac{4^{-N}}{27}\nabla^2a_I(M)
  <\frac{2\pi^{2p}}{27d!\,4^N}
       B\!\left(N+\frac12,d+3\right).
\]
For the other endpoint, the positive density-gap integrand is bounded
above by $\kappa_p(1-z)^2v_I(z)/(1-z/4)$, so
\[
  0<|Z_n-Y_{I,N}^{[2]}|
  <\frac{8\kappa_p\pi^{2p}}{3d!\,4^{N+1}}
       B\!\left(N+\frac12,d+3\right).
\]
Both estimates are uniform in the admissible target and anchor list.
\end{proof}

\begin{corollary}[Compatibility with the consecutive-anchor construction]
\label{cor:A-section10-14-compatibility}
Let $I_0=(1,\ldots,p)$.  Then
\[
  V_{I_0}=V_{n,p},\quad D_{I_0}=D_{n,p},\quad
  a_{I_0}(k)=\mathsf A_{n,p}(k),\quad
  b_{I_0}(k)=\mathsf B_{n,p}(k),\quad
  S_{I_0,N}=S_{n,p,N}.
\]
Consequently,
\begin{equation}\label{eq:A-section10-14-compatibility}
  \boxed{Y_{I_0,N}^{[2]}=\widehat T_{n,p,N}.}
\end{equation}
Thus Section~14 identifies the auxiliary two-point center from
Section~10 as one endpoint of a strict two-sided enclosure, with
the opposite endpoint constructed from the actual Hausdorff moment
correction.
\end{corollary}
\begin{proof}
For the consecutive list $I_0$, the normalization system
\eqref{eq:A-normalization-system} is exactly the system
\eqref{eq:E-c-system} of Section~10.  Uniqueness gives
$V_{I_0}=V_{n,p}$, hence $D_{I_0}=D_{n,p}$ and
$S_{I_0,N}=S_{n,p,N}$.  Substitution into the definitions of
$a_I$ and $b_I$ gives the two coefficient identities.  Finally,
$\mathcal B_{I_0,N}^{[2]}=\widehat R_{n,p,N}$ by
\cref{eq:A-aux-two-point,eq:E-two-point-tail}; the definitions of
$Y$ and $\widehat T$ then give the claimed identity.
\end{proof}

To describe the first nonvanishing correction beyond the leading
endpoint coefficient, define
\begin{equation}\label{eq:A-Lambda-definition}
  \Lambda_I:=u_{n-p-1}-\sum_{j=1}^{p}c_{I,j}u_{i_j-p-1},
\end{equation}
with the convention $u_r=0$ for $r<0$.  By
\cref{eq:A-primitive-expansion,eq:A-H-V},
\[
\mathscr H_J(x)=\frac{x^d}{d!}
-\frac{\Lambda_I}{\Delta_I}\frac{x^{d+2}}{(d+2)!}
+O_I(x^{d+4})\qquad(x\to0).
\]
The primitive expansion and the two envelope bounds give
\begin{equation}\label{eq:A-Lambda-bounds}
  (d+1)(d+2)\Delta_I\le\Lambda_I
  \le\kappa_p(d+1)(d+2)\Delta_I.
\end{equation}
Indeed,
\[
\mathscr H_p^+(x)=\frac{x^d}{d!}-\frac{x^{d+2}}{d!},
\qquad
\mathscr H_p^-(x)=\frac{x^d}{d!}
   -\kappa_p\frac{x^{d+2}}{d!}+O(x^{d+4}).
\]
Compare these with
$\mathscr H_J(x)=x^d/d!-(\Lambda_I/\Delta_I)x^{d+2}/(d+2)!+O(x^{d+4})$.
Subtract the common leading term, divide by $x^{d+2}$, and let
$x\downarrow0$.  The pointwise envelope inequalities yield the
non-strict coefficient bounds in \cref{eq:A-Lambda-bounds}; strict
pointwise inequality alone does not force strictness of the limiting
coefficient.  In particular, the leading coefficient in the last
asymptotic below is strictly positive.

\begin{theorem}[Two-sided width and asymptotics]
\label{thm:A-two-sided-width}
The interval width is
\begin{equation}\label{eq:A-two-sided-width}
  \mathcal W_{I,N}=|Y_{I,N}^{[2]}-X_{I,N}^{[2]}|
  =4^{-M}\left(\frac89g_I(M)+\frac49g_I(M+1)\right).
\end{equation}
It has the following explicit target- and anchor-uniform bound:
\begin{equation}\label{eq:A-two-sided-width-uniform}
  0<\mathcal W_{I,N}
  <\frac{8\kappa_p\pi^{2p}}{3d!\,4^{N+1}}
       B\!\left(N+\frac12,d+3\right).
\end{equation}
Indeed, $g_I(k)$ is a positive Hausdorff moment sequence and hence
strictly decreasing, while \cref{eq:A-moment-gap} gives
$g_I(M)<\kappa_p\nabla^2b_I(M)$.  Every nonzero $x_m=(1-m\sqrt z)_+$ satisfies $x_m\le1-z$,
and there are at most $z^{-1/2}$ such terms.  Therefore
\[
  v_I(z)\le\frac{\pi^{2n}\Delta_I}{d!}
             z^{-1/2}(1-z)^d,
\]
which gives
\[
  \nabla^2b_I(M)
  \le\frac{\pi^{2n}\Delta_I}{d!}
       B\!\left(M-\frac12,d+3\right)
  <\frac{2\pi^{2p}}{d!}
       B\!\left(N+\frac12,d+3\right),
\]
by \cref{eq:A-Delta-uniform}.  This proves
\cref{eq:A-two-sided-width-uniform}.
For fixed $n,p,I$,
\begin{align}
  g_I(M)&\sim\frac{\pi^{2n}\Lambda_I}{2^{d+2}M^{d+3}},
  \\
  \mathcal W_{I,N}&\sim
  \frac{\pi^{2n}\Lambda_I}
       {3\cdot2^{d+2}4^NM^{d+3}},
  \\
  |Z_n-X_{I,N}^{[2]}|&\sim
  \frac{\pi^{2n}\Delta_I(d+1)(d+2)}
       {27\cdot2^d4^NM^{d+3}},
\end{align}
where $\Lambda_I$ is defined in \cref{eq:A-Lambda-definition}.
Moreover,
\[
  |Z_n-Y_{I,N}^{[2]}|\sim
  \frac{\pi^{2n}}{3\cdot2^{d+2}4^NM^{d+3}}
  \left(\Lambda_I-\frac49(d+1)(d+2)\Delta_I\right).
\]
\end{theorem}
\begin{proof}
The expansion \eqref{eq:A-primitive-expansion} gives
\[
  \mathscr H_J(x)=\frac{x^d}{d!}
  -\frac{\Lambda_I}{\Delta_I}\frac{x^{d+2}}{(d+2)!}
  +O_I(x^{d+4}).
\]
For $z>1/4$, only $m=1$ contributes to both densities.  With
\[
  x=1-\sqrt z=\frac{1-z}{1+\sqrt z}
  \sim\frac{1-z}{2},
\]
this yields the explicit difference
\begin{equation}\label{eq:A-density-gap-endpoint}
  v_I(z)-w_I(z)=
  \frac{\pi^{2n}\Lambda_I}{2^{d+2}(d+2)!}
  (1-z)^{d+2}\bigl(1+O_I(1-z)\bigr)
  \qquad(z\uparrow1).
\end{equation}
Consequently, by the beta integral,
\[
\begin{aligned}
  g_I(M)
  &=\int_0^1z^{M-1}(v_I(z)-w_I(z))\,\dd z\\
  &\sim\frac{\pi^{2n}\Lambda_I}{2^{d+2}(d+2)!}
       B(M,d+3)
   \sim\frac{\pi^{2n}\Lambda_I}{2^{d+2}M^{d+3}}.
\end{aligned}
\]
The width formula then gives the second asymptotic.  The actual
endpoint asymptotic is the case $\ell=2$ of
\cref{eq:A-extrapolation-uniform}; subtracting it from the width
asymptotic gives the last formula.  Its coefficient is positive by
\cref{eq:A-Lambda-bounds}, since
$(d+1)(d+2)\Delta_I>(4/9)(d+1)(d+2)\Delta_I$.
\end{proof}

\subsection{A strict direction for affine cross-order transfer}

\begin{lemma}[Strict cross-order inequality]
\label{lem:A-strict-cross-order}
For all integers $m>n\ge1$,
\begin{equation}\label{eq:A-strict-zeta-order}
  \zetaR(2m+1)<\frac{u_m}{u_n}\pi^{2(m-n)}\zetaR(2n+1).
\end{equation}
\end{lemma}
\begin{proof}
Apply the one-anchor arbitrary normalization with target $m$ and
anchor list $I=(n)$.  The normalization coefficient is
$c_{I,1}=u_m/u_n$.  Define
\[
V_{m;n}(t)=U_m(t)-\frac{u_m}{u_n}U_n(t),
\qquad
P_{m;n}(t)=\int_t^1V_{m;n}(v)\,\dd v.
\]
Since $p=1$, the normalized primitive identity
\eqref{eq:A-H-V} and Theorem~\ref{thm:A-H-positive} give
\[
P_{m;n}(t)=-\Delta_{(n)}\mathscr H_{(n,m)}(1-t)<0,
\qquad 0<t<1,
\]
where $\Delta_{(n)}$ is the endpoint coefficient for target $m$
and anchor $n$.  The zero-mean condition on $V_{m;n}$ gives
$P_{m;n}(0)=P_{m;n}(1)=0$.

Recall that
\[
L(t)=\log\left(2\sin\frac{\pi t}{2}\right),
\qquad
L'(t)=\frac{\pi}{2}\cot\frac{\pi t}{2}>0
\quad(0<t<1).
\]
As $t\downarrow0$,
\[
P_{m;n}(t)=O(t),\qquad
L(t)=O(1+|\log t|),\qquad
L'(t)=O(t^{-1}).
\]
Consequently, $P_{m;n}(t)L(t)$ tends to zero at both endpoints,
and $P_{m;n}(t)L'(t)$ is integrable.  Since $P_{m;n}'=-V_{m;n}$,
integration by parts gives
\[
\begin{aligned}
\int_0^1V_{m;n}(t)L(t)\,\dd t
&=-\bigl[P_{m;n}(t)L(t)\bigr]_0^1
  +\int_0^1P_{m;n}(t)L'(t)\,\dd t\\
&=\int_0^1P_{m;n}(t)L'(t)\,\dd t<0.
\end{aligned}
\]
Finally, the extraction identity \eqref{eq:E-zeta-U} yields
\[
\begin{aligned}
&\zetaR(2m+1)
-\frac{u_m}{u_n}\pi^{2(m-n)}\zetaR(2n+1)\\
&\qquad=\pi^{2m}\int_0^1V_{m;n}(t)L(t)\,\dd t<0.
\end{aligned}
\]
This proves \cref{eq:A-strict-zeta-order}.
\end{proof}
For $m,n\ge2$, retain $\mathcal D_{m,n}$ from
\cref{eq:cross-anchor-diff} and define
\begin{align}
  A_{m,n}&=\frac{2n+1}{2m+1}\frac{u_m}{u_n}e^{2(m-n)},
  \\
  B_{m,n}&=\frac{2e^{2m+1}}{(2m+1)\pi}
  \left[\mathcal D_{m,n}'(0)
  -\sum_{k=1}^{\infty}\frac{\mathcal D_{m,n}(2k)|B_{2k}|\pi^{2k}}
  {2k(2k)!}\right].
\end{align}
The series converges absolutely by \cref{thm:cross-anchor-elimination}.

\begin{theorem}[Strict affine transfer]
\label{thm:A-affine-transfer}
For $m>n\ge2$,
\begin{equation}\label{eq:A-affine-transfer}
  \beta_m=A_{m,n}\beta_n+B_{m,n},
  \qquad B_{m,n}<0,
  \qquad 0<\beta_m<A_{m,n}\beta_n.
\end{equation}
Moreover, the affine maps
$\mathcal T_{m,n}(y)=A_{m,n}y+B_{m,n}$ satisfy
\[
  \mathcal T_{m,n}\circ\mathcal T_{n,h}=\mathcal T_{m,h}
  \qquad(m,n,h\ge2).
\]
Finally, with $\eta(s)=\sum_{m\ge1}(-1)^{m-1}m^{-s}$,
\begin{equation}\label{eq:A-Xi-limit}
  \Xi_n:=\frac{\zetaR(2n+1)}{\pi^{2n}u_n}
  =\frac{(2n+1)\pi\beta_n}{2e^{2n+1}u_n}
  =\frac{\zetaR(2n+1)}{2\eta(2n)}
  \downarrow\frac12.
\end{equation}
\end{theorem}
\begin{proof}
The first identity follows by substituting the common-anchor
elimination formula \eqref{eq:cross-general-bernoulli} into
$\beta_k=2(e/\pi)^{2k+1}\zetaR(2k+1)/(2k+1)$.
The strict inequality \eqref{eq:A-strict-zeta-order} gives
$B_{m,n}<0$ and hence the two inequalities in
\cref{eq:A-affine-transfer}.  The composition law follows from
$A_{m,n}A_{n,h}=A_{m,h}$ and the additive identity
$\mathcal D_{m,n}+(u_m/u_n)\mathcal D_{n,h}=\mathcal D_{m,h}$.

The Fourier identity for $U_n$ gives
$\pi^{2n}u_n=2\eta(2n)$.  Thus the last equality in
\cref{eq:A-Xi-limit} holds.  Strict decrease follows from
\cref{eq:A-strict-zeta-order}, and the limit is $1/2$ because
$\zetaR(2n+1)\to1$ and $\eta(2n)\to1$.
\end{proof}

\section{Examples and reproducible coefficients}
For $n=2$,
\[
u_2=\frac7{360},\quad \delta_2=\frac1{20},\quad
V_2(t)=-\frac1{40}(1-t)^2+\frac1{24}(1-t)^4,
\]
and
\[
D_2(\sigma)=-\frac1{20(\sigma+1)_3}+\frac1{(\sigma+1)_5}
=-\frac{\sigma(\sigma+9)}{20(\sigma+1)_5},
\quad C_2(X)=\frac{X+9}{20}.
\]
Thus
\begin{equation}\label{eq:E-zeta5}
\zetaR(5)=\frac7{60}\pi^2A-\frac3{800}\pi^4
+\sum_{k=1}^{\infty}\frac{(2k+9)|B_{2k}|}{20(2k+5)!}\pi^{2k+4}.
\end{equation}
The first two positive corrections are $11\pi^6/604800$ and $13\pi^8/217728000$.

For $n=3$,
\[
u_3=\frac{31}{15120},\quad \delta_3=\frac1{140},
\]
\[
D_3(\sigma)=-\frac1{140(\sigma+1)_3}
+\frac1{6(\sigma+1)_5}-\frac1{(\sigma+1)_7},
\]
so
\[
C_3(X)=\frac{(X+4)[3(X+9)^2+8]}{420}.
\]
Therefore
\begin{equation}\label{eq:E-zeta7}
\begin{aligned}
\zetaR(7)={}&\frac{31}{2520}\pi^4A-\frac{251}{529200}\pi^6\\
&+\sum_{k=1}^{\infty}
\frac{(2k+4)[3(2k+9)^2+8]|B_{2k}|}{420(2k+7)!}\pi^{2k+6}.
\end{aligned}
\end{equation}

\subsection{A nonconsecutive pair of anchors}

For target $n=4$, take $p=2$ and $I=(1,3)$.  Direct solution of
\cref{eq:A-normalization-system} gives
\[
  c_{I,1}=-\frac{551}{5443200},
  \qquad c_{I,2}=\frac{239}{2160},
  \qquad \Delta_I=\frac{13}{12960}.
\]
The rational moment function is
\[
  D_I(X)=
  \frac{X(13X^2+338X+2277)}
  {12960(X+1)(X+2)(X+3)(X+5)(X+6)(X+7)(X+8)(X+9)},
\]
with $D_I'(0)=253/130636800$.  Hence
\[
\begin{aligned}
  \zetaR(9)={}&-
  \frac{551}{5443200}\pi^6\zetaR(3)
  +\frac{239}{2160}\pi^2\zetaR(7)
  +\frac{253}{130636800}\pi^8\\
  &-\pi^8\sum_{k=1}^{\infty}
  \frac{D_I(2k)\zetaR(2k)}{k4^k}.
\end{aligned}
\]
Since $D_I(2k)>0$, the tail has the sign prescribed by
\cref{eq:A-remainder-sign}.  This example illustrates that the
anchor list need not be consecutive.

\section{Conclusions and limitations}

Starting from Euler's infinite sine product, the paper uses the even--odd decomposition of a regularized logarithm to construct a unified generating framework for even and odd zeta values. Even values are extracted from logarithmic-sine Taylor coefficients, recovering Euler's classical formula; odd values are extracted from an antisymmetric generating function. The Vieta power-sum recurrence for the reciprocal scale $r=e/\pi$ gives exact order-by-order elementary closed-form inversion identities between the Taylor and finite-radical descriptions.

The adjacent odd-value theorem combines the first even-part Taylor coefficient with two consecutive odd-part coefficients. A fixed scaled-orthogonal frame produces sum, difference, product, and discriminant coordinates, and the strict order of adjacent odd zeta values determines the positive square-root branch. This yields labelled quadratic recovery formulas for the adjacent pair.

The normalized antisymmetric Taylor coefficients also have a cross-order multiplicative structure. The ratios $q_k=\beta_k/\zeta(2k+1)$ satisfy a first-order recurrence and a second-order identity with the scale eliminated. The even-part coefficients give a joint recurrence, while normalization by even zeta values yields another cross-order formula. The algebraicity of this normalized sequence is equivalent to the algebraicity of the scale $e/\pi$, leading to conditional arithmetic implications for $e+\pi$.

On the analytic side, a rational polynomial family $U_n$ is uniquely determined by a second-order differential recurrence, endpoint conditions, and zero mean. Its common generating function is $z\cos((1-t)z)/\sin z$. The same family gives the endpoint extraction formula for even values and the logarithmic-sine integral extraction formula for odd values. Anchoring an endpoint-normalized kernel at $A=\zeta(3)$ produces a unique sign-changing residual kernel and rational-moment sign properties, leading to positive-term Bernoulli series, strict finite enclosures, nesting, and explicit target-order-uniform errors.

The common-anchor elimination theorem applies to every pair $m,n\ge2$. A suitable linear combination of the single-anchor formulas cancels the $\zeta(3)$ term and gives an explicit Bernoulli-series relation between two higher odd zeta values. The case of $\zeta(5)$ and $\zeta(7)$ has a rational coefficient function and strictly positive series terms. The multi-anchor extension further proves uniqueness of the normalization coefficients and endpoint-cancellation optimality in the prescribed affine space. Section 10 constructs a two-point center with uniform error order $O_p(4^{-N}(N+1)^{-2p-4})$. Sections 13--14 extend the moment analysis to arbitrary fixed extrapolation order and, for the consecutive-anchor choice, identify the Section 10 center as one endpoint of a strict two-sided interval; both endpoints retain the same uniform error order.

The identities established here do not by themselves prove irrationality or transcendence of higher odd zeta values. They give exact relationships among generating functions, Taylor coefficients, scale recurrences, anchor elimination, and error control. Further work may investigate higher positive-moment extrapolation, the error constants as the number of anchors grows, and the sign and asymptotic structure of cross-order Bernoulli-series relations.

\end{document}